\documentclass[11pt,a4paper]{article}
\makeatletter
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[top=25.5mm,bottom=25mm,left=30mm,right=27mm,headheight=24pt,headsep=20pt,footskip=32pt]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{newpxtext,newpxmath}
\newcommand*{\SourceSansPro@scale}{0.94}

\usepackage{microtype}
\usepackage{tikz,fancyhdr,needspace,booktabs,array}
\usetikzlibrary{arrows.meta,decorations.pathreplacing}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{colorlinks=true,urlcolor=jade,linkcolor=jade,citecolor=jade,
  hypertexnames=false,pdfauthor={Sinity},pdfdisplaydoctitle=true}
\DeclareUnicodeCharacter{2115}{\ensuremath{\mathbb{N}}}
\DeclareUnicodeCharacter{2208}{\ensuremath{\in}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\le}}
\DeclareUnicodeCharacter{2200}{\ensuremath{\forall}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\DeclareUnicodeCharacter{27E8}{\ensuremath{\langle}}
\DeclareUnicodeCharacter{27E9}{\ensuremath{\rangle}}
\DeclareUnicodeCharacter{03B1}{\ensuremath{\alpha}}
\definecolor{ink}{HTML}{152B38}
\definecolor{bodyink}{HTML}{17232B}
\definecolor{jade}{HTML}{006F68}
\definecolor{clay}{HTML}{994925}
\definecolor{plum}{HTML}{6A4C93}
\definecolor{muted}{HTML}{4B626B}
\definecolor{thinrule}{HTML}{B9CDCC}
\definecolor{sea}{HTML}{D9EFEB}
\definecolor{paper}{HTML}{F0F5F5}
\definecolor{warm}{HTML}{F9E5D8}
\definecolor{amber}{HTML}{FFF4DC}
\colorlet{lacquer}{clay}\colorlet{wash}{paper}
\AtBeginDocument{%
  \setlength{\abovedisplayskip}{7pt plus 1.5pt minus 1.5pt}%
  \setlength{\belowdisplayskip}{7pt plus 1.5pt minus 1.5pt}%
  \setlength{\abovedisplayshortskip}{4pt plus 1pt minus 1pt}%
  \setlength{\belowdisplayshortskip}{7pt plus 1.5pt minus 1.5pt}%
  \color{bodyink}}
\newcommand{\smallcapline}[1]{{\sffamily\bfseries\fontsize{8.4}{10}\selectfont\textls[120]{#1}}}
\newcommand{\orient}[1]{\textcolor{jade}{\smallcapline{#1}}}
\newcommand{\hairline}{\par\nointerlineskip{\color{thinrule}\hrule height .45pt}\nointerlineskip}
\newcommand{\masthead}[1]{{\color{muted}\sffamily\fontsize{9.2}{11}\selectfont #1}}
\newcommand{\slashsep}{\hspace{1.2em}\textcolor{thinrule}{/}\hspace{1.2em}}
\newcommand{\bd}[1]{\textbf{\color{ink}#1}}
\newcommand{\lead}[1]{\par\noindent\bd{#1}\enspace}
\newcommand{\word}[1]{\textnormal{\texttt{#1}}}
\newcommand{\lean}[1]{\leavevmode{\ttfamily\small\detokenize{#1}}}
\newcommand{\flushend}[1]{\unskip\nobreak\hfil\penalty50\hskip1em\hbox{}\nobreak\hfil\hbox{#1}%
  {\parfillskip=0pt\finalhyphendemerits=0\par}}
\newcommand{\pmark}{\flushend{\textcolor{jade}{$\blacksquare$}}}

\newcommand{\@field}{}\newcommand{\field}[1]{\renewcommand{\@field}{#1}}
\newcommand{\@short}{}\newcommand{\shorttitle}[1]{\renewcommand{\@short}{#1}}
\newcommand{\@version}{}\newcommand{\version}[1]{\renewcommand{\@version}{#1}}
\newcommand{\@pdate}{}\newcommand{\paperdate}[1]{\renewcommand{\@pdate}{#1}}
\newcommand{\@flinks}{}\newcommand{\footlinks}[1]{\renewcommand{\@flinks}{#1}}
\newcommand{\papertitle}[3][30]{\thispagestyle{opening}\pdfbookmark[0]{\@short}{title}%
  {\fontsize{#1}{\fpeval{1.14*#1}}\selectfont\bfseries\color{ink}#2\par}\vspace{8pt}%
  {\sffamily\color{ink}\large\bfseries Sinity\par}%
  {\sffamily\small\color{muted}#3\par}\vspace{9pt}}
\AtEndDocument{\label{lastpage}}
\renewcommand{\headrule}{\hbox to\headwidth{\color{thinrule}\leaders\hrule height .4pt\hfill}}
\fancypagestyle{opening}{%
  \fancyhead[L]{\color{jade}\smallcapline{\@field}}%
  \fancyhead[R]{\masthead{\ifx\@version\@empty\else\@version\slashsep\fi\@pdate}}%
  \fancyfoot[L]{\masthead{\@flinks}}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-10pt plus -3pt minus -2pt}{2.6pt}%
  {\color{jade}\sffamily\bfseries\fontsize{12.6}{15.5}\selectfont}}
\newcommand{\parttitle}[2]{\Needspace{7\baselineskip}\par\addvspace{16pt}%
  \phantomsection\def\@currentlabel{#1}\label{sec:#1}\pdfbookmark[1]{#1\space\space#2}{sec:#1}%
  {\color{ink}\fontsize{18}{22}\selectfont\bfseries
  \noindent\llap{\textcolor{jade}{\fontsize{15}{18}\selectfont #1}\hspace{11pt}}#2\par}%
  \nobreak\vspace{1.5pt}\@afterheading}
\let\stitle\parttitle
\newcommand{\thmbox}[2]{\par\vspace{10pt}\hairline\vspace{7pt}\orient{#1}\par\nobreak{#2\par}\vspace{7pt}\hairline\vspace{7pt}}
\newcommand{\@leansmall}[1]{{\ttfamily\detokenize{#1}}}
\newcommand{\@endtag}{}
\newcommand{\stmt}[2][jade]{\par\if@nobreak\vspace{2pt}\nobreak\else\Needspace{3\baselineskip}\addvspace{7pt}\fi\gdef\@endtag{}%
  \noindent\textcolor{#1}{\smallcapline{#2}}\quad\ignorespaces}
\newcommand{\thm}[2]{\stmt{THEOREM #1}\gdef\@endtag{\@leansmall{#2}}}
\newcommand{\lem}[2]{\stmt{LEMMA #1}\gdef\@endtag{\@leansmall{#2}}}
\newcommand{\cathm}[1]{\stmt[clay]{COMPUTER-ASSISTED THEOREM #1}}
\newcommand{\wthm}[1]{\stmt[clay]{THEOREM #1}\gdef\@endtag{\textcolor{clay}{\sffamily written proof, not formalized}}}
\newsavebox{\@tagbox}
\newcommand{\upr}{\ifx\@endtag\@empty\par\else
  \sbox{\@tagbox}{\footnotesize\color{muted}[\@endtag]}%
  \ifdim\wd\@tagbox>\linewidth\par{\raggedleft\footnotesize\color{muted}[\@endtag]\par}%
  \else\flushend{\usebox{\@tagbox}}\fi\fi\gdef\@endtag{}\addvspace{3pt}}
\newcommand{\leanend}[1]{\flushend{\footnotesize\color{muted}[\@leansmall{#1}]}}
\newcommand{\pf}{\par\noindent\textit{Proof.}\ \ignorespaces}

\renewcommand{\tagform@}[1]{\maketag@@@{\color{jade}\sffamily\small(\ignorespaces#1\unskip\@@italiccorr)}}
\newcommand{\figcaption}[2]{\par\vspace{2pt}{\small\bd{Figure #1.}\enspace #2\par}\vspace{5pt}}
\newcommand{\fig}[3]{\par\addvspace{9pt}\noindent\begin{minipage}{\linewidth}{\centering #2\par}\vspace{7pt}%
  {\small\bd{Figure #1.}\enspace #3\par}\end{minipage}\par\addvspace{9pt}}

\newcommand{\entry}[2]{\par\noindent\hangindent=1.7em\hangafter=1%
  \makebox[1.7em][l]{\textcolor{jade}{\sffamily\bfseries #1}}#2\par}
\newlength{\bibwidth}
\newcommand{\references}{\par\addvspace{14pt}\Needspace{6\baselineskip}\hairline\vspace{7pt}%
  \phantomsection\pdfbookmark[1]{References}{refs}\orient{REFERENCES}\par\nobreak}
\newcommand{\bibentry}[2]{{\small\emergencystretch=3em\par\noindent\hangindent=\bibwidth\hangafter=1%
  \hypertarget{bib:#1}{\makebox[\bibwidth][l]{\textcolor{jade}{\sffamily\bfseries #1}}}#2\par}}
\renewcommand{\cite}[2][]{\textcolor{jade}{[\def\@sep{}\@for\@k:=#2\do{\@sep\def\@sep{,\,}%
  \hyperlink{bib:\@k}{\@k}}%
  \if\relax\detokenize{#1}\relax\else, #1\fi]}}
\newcommand{\provenance}[1]{\par\addvspace{12pt}\Needspace{4\baselineskip}\hairline\vspace{7pt}{\sffamily\small\color{muted}\bd{Provenance.} #1\par}}

\newcommand{\offer}[2]{\begin{tikzpicture}[x=9mm,y=1mm,baseline=0]
  \foreach \l/\k [count=\i] in {#2} {\global\let\offern\i}
  \coordinate (r) at ({(\offern+1)/2},15);
  \foreach \l/\k [count=\i] in {#2} {\if x\k
      \draw[clay,line width=.7pt,densely dashed] (r)--(\i,3.2);\draw[clay,line width=.7pt,fill=white] (\i,0) circle[radius=2.5mm];
      \node[inner sep=0pt,text=clay] at (\i,0) {\small\word{\l}};
    \else\draw[jade,line width=.8pt] (r)--(\i,3.2);\fill[jade] (\i,0) circle[radius=2.6mm];
      \node[inner sep=0pt,text=white] at (\i,0) {\small\word{\l}};\fi}
  \fill[ink] (r) circle[radius=.8mm];\node[anchor=south,inner sep=5pt] at (r) {\word{#1}};
\end{tikzpicture}}
\makeatother
\hypersetup{pdftitle={Odd tiles and the gcd of a perfect squared square},pdfsubject={How many tiles of a perfect squared square are not divisible by a prime},pdfkeywords={perfect squared squares, perfect squared rectangles, parity, gcd, Lean, Mathlib}}
\field{TILINGS}\version{Version 8}\paperdate{24 December 2026}
\shorttitle{Odd tiles and the gcd of a perfect squared square}
\footlinks{\hyperref[lean]{Lean verification}\slashsep\hyperref[open]{Open questions}}
\newcommand{\nm}{\operatorname{nm}}
\begin{document}
\papertitle[27]{Odd tiles and the gcd\\of a perfect squared square}{Directed by Sinity. Proofs, Lean code, computations and text by AI systems. No human mathematical review.}
{\small
\lead{Abstract.}
A perfect squared square is a square dissected into at least two squares of
distinct integer sides. We prove that deleting any seven of the tiles never changes the
greatest common divisor of the sides, and that deleting eight can at most double it. This is best possible: in a square
of side $110$, deleting the eight odd tiles changes the gcd from $1$ to~$2$.
The reason is a bound for each prime and for $4$. If the sides have gcd one, at least eight of them are odd, and
at least nine if the side of the board is odd. At least nine are not divisible by $3$ if $3$ divides the side of the
board, and at least ten otherwise. These four bounds are sharp. For every prime from $5$ on, at least ten sides are not
divisible by it, and at least ten are not divisible by $4$. So nine deletions never multiply the gcd by~$4$. Computer searches, not verified in Lean, give the exact minimum for $4$ and for $5$: eleven and twelve sides, or twelve and fourteen if $4$ or $5$ divides the side of the board. They also show that nine deletions multiply the gcd by at most~$3$. For rectangles, two deletions never change the
gcd and three can. We also bound every prime that divides a side of the board or of a tile, but not all sides, by the number $k$ of tiles whose side it does not divide: it is at most $\binom k{\lfloor k/2\rfloor}$, for every rectangle.
All numbered theorems and lemmas outside Section~9 are verified in Lean~4 with Mathlib.\par}

\stitle{1}{Introduction}

A \emph{perfect squared rectangle} is a rectangle dissected into at least two
squares, its \emph{tiles}, no two of the same size. A \emph{perfect squared square}
is one whose outer rectangle, the \emph{board}, is a square. The \emph{order} is the number of tiles. We take all sides to be integers, which
is no restriction up to scaling (Theorem~2.2).
Dividing by their gcd gives a \emph{primitive} dissection, whose sides have gcd one.

Suppose somebody removes a few tiles from the list of sides and tells us the gcd of
the rest. Is it still the gcd of the whole list? For an arbitrary list of numbers one
missing entry can change the answer. In a perfect squared square, it takes eight.

\thmbox{THEOREM 1.1}{Deleting at most seven tiles from a perfect squared square never changes the gcd of the
sides.\leanend{delete_seven}}

Eight deletions can change it, but only in one way: they leave the gcd as it was or double it (Theorem~1.3).

The question is about one modulus at a time. In a primitive dissection, a set of deleted tiles leaves only multiples of $m$ exactly when it
contains all sides that $m$ does not divide. How many are there?

\thm{1.2}{eight_nine, nine_ten, ten_nonmult, ten_nonmult_four_square}
In a primitive perfect squared square of side $n$,\\
\textup{(a)} at least eight sides are odd if $n$ is even, and at least nine if $n$ is odd;\\
\textup{(b)} at least nine sides are not divisible by $3$ if $3\mid n$, and at least ten if $3\nmid n$;\\
\textup{(c)} for every prime $p\ge5$, at least ten sides are not divisible by $p$;\\
\textup{(d)} at least ten sides are not divisible by $4$.\\
The bounds in \textup{(a)} and \textup{(b)} are attained.\upr

So every modulus $m\ge3$ fails to divide at least nine sides, because $m$ is divisible by $4$ or by an odd prime. Only $m=2$ can have exactly eight nonmultiples.

\noindent\begin{minipage}{\linewidth}
\noindent\begin{minipage}[t]{.487\linewidth}\centering
\begin{tikzpicture}[x=0.618182mm,y=0.618182mm]
\filldraw[fill=paper,draw=white,line width=.5pt] (0,0) rectangle ++(60,60);
\node[inner sep=0pt,text=muted,font=\sffamily\bfseries\fontsize{12}{13}\selectfont] at (30,30) {60};
\filldraw[fill=paper,draw=white,line width=.5pt] (60,0) rectangle ++(50,50);
\node[inner sep=0pt,text=muted,font=\sffamily\bfseries\fontsize{12}{13}\selectfont] at (85,25) {50};
\filldraw[fill=jade,draw=white,line width=.5pt] (60,50) rectangle ++(23,23);
\node[inner sep=0pt,text=white,font=\sffamily\bfseries\fontsize{12}{13}\selectfont] at (71.5,61.5) {23};
\filldraw[fill=jade,draw=white,line width=.5pt] (83,50) rectangle ++(27,27);
\node[inner sep=0pt,text=white,font=\sffamily\bfseries\fontsize{12}{13}\selectfont] at (96.5,63.5) {27};
\filldraw[fill=paper,draw=white,line width=.5pt] (0,60) rectangle ++(24,24);
\node[inner sep=0pt,text=muted,font=\sffamily\bfseries\fontsize{12}{13}\selectfont] at (12,72) {24};
\filldraw[fill=paper,draw=white,line width=.5pt] (24,60) rectangle ++(22,22);
\node[inner sep=0pt,text=muted,font=\sffamily\bfseries\fontsize{12}{13}\selectfont] at (35,71) {22};
\filldraw[fill=paper,draw=white,line width=.5pt] (46,60) rectangle ++(14,14);
\node[inner sep=0pt,text=muted,font=\sffamily\bfseries\fontsize{9.3}{13}\selectfont] at (53,67) {14};
\filldraw[fill=jade,draw=white,line width=.5pt] (60,73) rectangle ++(7,7);
\node[inner sep=0pt,text=white,font=\sffamily\bfseries\fontsize{6.2}{13}\selectfont] at (63.5,76.5) {7};
\filldraw[fill=paper,draw=white,line width=.5pt] (67,73) rectangle ++(16,16);
\node[inner sep=0pt,text=muted,font=\sffamily\bfseries\fontsize{10.7}{13}\selectfont] at (75,81) {16};
\filldraw[fill=paper,draw=white,line width=.5pt] (46,74) rectangle ++(8,8);
\node[inner sep=0pt,text=muted,font=\sffamily\bfseries\fontsize{6.2}{13}\selectfont] at (50,78) {8};
\filldraw[fill=paper,draw=white,line width=.5pt] (54,74) rectangle ++(6,6);
\node[inner sep=0pt,text=muted,font=\sffamily\bfseries\fontsize{6.2}{13}\selectfont] at (57,77) {6};
\filldraw[fill=paper,draw=white,line width=.5pt] (83,77) rectangle ++(12,12);
\node[inner sep=0pt,text=muted,font=\sffamily\bfseries\fontsize{8.0}{13}\selectfont] at (89,83) {12};
\filldraw[fill=jade,draw=white,line width=.5pt] (95,77) rectangle ++(15,15);
\node[inner sep=0pt,text=white,font=\sffamily\bfseries\fontsize{10.0}{13}\selectfont] at (102.5,84.5) {15};
\filldraw[fill=jade,draw=white,line width=.5pt] (54,80) rectangle ++(13,13);
\node[inner sep=0pt,text=white,font=\sffamily\bfseries\fontsize{8.7}{13}\selectfont] at (60.5,86.5) {13};
\filldraw[fill=paper,draw=white,line width=.5pt] (24,82) rectangle ++(2,2);
\filldraw[fill=paper,draw=white,line width=.5pt] (26,82) rectangle ++(28,28);
\node[inner sep=0pt,text=muted,font=\sffamily\bfseries\fontsize{12}{13}\selectfont] at (40,96) {28};
\filldraw[fill=paper,draw=white,line width=.5pt] (0,84) rectangle ++(26,26);
\node[inner sep=0pt,text=muted,font=\sffamily\bfseries\fontsize{12}{13}\selectfont] at (13,97) {26};
\filldraw[fill=paper,draw=white,line width=.5pt] (67,89) rectangle ++(4,4);
\filldraw[fill=jade,draw=white,line width=.5pt] (71,89) rectangle ++(21,21);
\node[inner sep=0pt,text=white,font=\sffamily\bfseries\fontsize{12}{13}\selectfont] at (81.5,99.5) {21};
\filldraw[fill=jade,draw=white,line width=.5pt] (92,89) rectangle ++(3,3);
\filldraw[fill=paper,draw=white,line width=.5pt] (92,92) rectangle ++(18,18);
\node[inner sep=0pt,text=muted,font=\sffamily\bfseries\fontsize{12}{13}\selectfont] at (101,101) {18};
\filldraw[fill=jade,draw=white,line width=.5pt] (54,93) rectangle ++(17,17);
\node[inner sep=0pt,text=white,font=\sffamily\bfseries\fontsize{11.3}{13}\selectfont] at (62.5,101.5) {17};
\draw[ink,line width=.45pt] (0,0) rectangle (110,110);
\end{tikzpicture}

\vspace{5pt}\orient{EVEN BOARD}\par
{\sffamily\small Side 110\enspace$\cdot$\enspace22 tiles\enspace$\cdot$\enspace\textcolor{jade}{\bfseries 8 odd}}
\end{minipage}\hfill
\begin{minipage}[t]{.487\linewidth}\centering
\begin{tikzpicture}[x=0.489209mm,y=0.489209mm]
\filldraw[fill=paper,draw=white,line width=.5pt] (0,0) rectangle ++(80,80);
\node[inner sep=0pt,text=muted,font=\sffamily\bfseries\fontsize{12}{13}\selectfont] at (40,40) {80};
\filldraw[fill=lacquer,draw=white,line width=.5pt] (80,0) rectangle ++(59,59);
\node[inner sep=0pt,text=white,font=\sffamily\bfseries\fontsize{12}{13}\selectfont] at (109.5,29.5) {59};
\filldraw[fill=lacquer,draw=white,line width=.5pt] (80,59) rectangle ++(21,21);
\node[inner sep=0pt,text=white,font=\sffamily\bfseries\fontsize{11.1}{13}\selectfont] at (90.5,69.5) {21};
\filldraw[fill=paper,draw=white,line width=.5pt] (101,59) rectangle ++(38,38);
\node[inner sep=0pt,text=muted,font=\sffamily\bfseries\fontsize{12}{13}\selectfont] at (120,78) {38};
\filldraw[fill=paper,draw=white,line width=.5pt] (0,80) rectangle ++(26,26);
\node[inner sep=0pt,text=muted,font=\sffamily\bfseries\fontsize{12}{13}\selectfont] at (13,93) {26};
\filldraw[fill=lacquer,draw=white,line width=.5pt] (26,80) rectangle ++(19,19);
\node[inner sep=0pt,text=white,font=\sffamily\bfseries\fontsize{10.0}{13}\selectfont] at (35.5,89.5) {19};
\filldraw[fill=lacquer,draw=white,line width=.5pt] (45,80) rectangle ++(15,15);
\node[inner sep=0pt,text=white,font=\sffamily\bfseries\fontsize{7.9}{13}\selectfont] at (52.5,87.5) {15};
\filldraw[fill=paper,draw=white,line width=.5pt] (60,80) rectangle ++(14,14);
\node[inner sep=0pt,text=muted,font=\sffamily\bfseries\fontsize{7.4}{13}\selectfont] at (67,87) {14};
\filldraw[fill=lacquer,draw=white,line width=.5pt] (74,80) rectangle ++(27,27);
\node[inner sep=0pt,text=white,font=\sffamily\bfseries\fontsize{12}{13}\selectfont] at (87.5,93.5) {27};
\filldraw[fill=lacquer,draw=white,line width=.5pt] (60,94) rectangle ++(1,1);
\filldraw[fill=lacquer,draw=white,line width=.5pt] (61,94) rectangle ++(13,13);
\node[inner sep=0pt,text=white,font=\sffamily\bfseries\fontsize{6.9}{13}\selectfont] at (67.5,100.5) {13};
\filldraw[fill=paper,draw=white,line width=.5pt] (45,95) rectangle ++(16,16);
\node[inner sep=0pt,text=muted,font=\sffamily\bfseries\fontsize{8.5}{13}\selectfont] at (53,103) {16};
\filldraw[fill=paper,draw=white,line width=.5pt] (101,97) rectangle ++(18,18);
\node[inner sep=0pt,text=muted,font=\sffamily\bfseries\fontsize{9.5}{13}\selectfont] at (110,106) {18};
\filldraw[fill=paper,draw=white,line width=.5pt] (119,97) rectangle ++(20,20);
\node[inner sep=0pt,text=muted,font=\sffamily\bfseries\fontsize{10.6}{13}\selectfont] at (129,107) {20};
\filldraw[fill=lacquer,draw=white,line width=.5pt] (26,99) rectangle ++(7,7);
\node[inner sep=0pt,text=white,font=\sffamily\bfseries\fontsize{6.2}{13}\selectfont] at (29.5,102.5) {7};
\filldraw[fill=paper,draw=white,line width=.5pt] (33,99) rectangle ++(12,12);
\node[inner sep=0pt,text=muted,font=\sffamily\bfseries\fontsize{6.3}{13}\selectfont] at (39,105) {12};
\filldraw[fill=lacquer,draw=white,line width=.5pt] (0,106) rectangle ++(33,33);
\node[inner sep=0pt,text=white,font=\sffamily\bfseries\fontsize{12}{13}\selectfont] at (16.5,122.5) {33};
\filldraw[fill=paper,draw=white,line width=.5pt] (61,107) rectangle ++(32,32);
\node[inner sep=0pt,text=muted,font=\sffamily\bfseries\fontsize{12}{13}\selectfont] at (77,123) {32};
\filldraw[fill=paper,draw=white,line width=.5pt] (93,107) rectangle ++(8,8);
\node[inner sep=0pt,text=muted,font=\sffamily\bfseries\fontsize{6.2}{13}\selectfont] at (97,111) {8};
\filldraw[fill=paper,draw=white,line width=.5pt] (33,111) rectangle ++(28,28);
\node[inner sep=0pt,text=muted,font=\sffamily\bfseries\fontsize{12}{13}\selectfont] at (47,125) {28};
\filldraw[fill=paper,draw=white,line width=.5pt] (93,115) rectangle ++(24,24);
\node[inner sep=0pt,text=muted,font=\sffamily\bfseries\fontsize{12}{13}\selectfont] at (105,127) {24};
\filldraw[fill=paper,draw=white,line width=.5pt] (117,115) rectangle ++(2,2);
\filldraw[fill=paper,draw=white,line width=.5pt] (117,117) rectangle ++(22,22);
\node[inner sep=0pt,text=muted,font=\sffamily\bfseries\fontsize{11.6}{13}\selectfont] at (128,128) {22};
\draw[ink,line width=.45pt] (0,0) rectangle (139,139);
\end{tikzpicture}

\vspace{5pt}\textcolor{lacquer}{\smallcapline{ODD BOARD}}\par
{\sffamily\small Side 139\enspace$\cdot$\enspace23 tiles\enspace$\cdot$\enspace\textcolor{lacquer}{\bfseries 9 odd}}
\end{minipage}

\vspace{7pt}
\figcaption{1}{The two bounds for odd sides are attained. Dark tiles have odd sides. Tiles of side below six carry no label; the odd ones
among them are the tile of side~3 on the left and the tile of side~1 on the right. Left: Duijvestijn's square 110A \cite{1}. Right: the square listed in \cite{1} with the code beginning $80,59,21,38$.}
\end{minipage}

\thm{1.3}{delete_eight_double, delete_nine_not_four}
\textup{(a)} Deleting at most eight tiles from a perfect squared square leaves the gcd of the sides unchanged or doubles it.\\
\textup{(b)} Deleting at most nine tiles never multiplies the gcd by a multiple of~$4$.\upr

Both happen, by Theorem~1.4(a). So Theorems 1.1 and~1.3 settle the first eight deletions: seven do nothing, and the eighth can only bring in a factor~$2$. For nine deletions the factor $3$ occurs too, by Theorem~1.4(c).

\thm{1.4}{Witness.eight_deletions_change, Witness.nine_odd, Witness.nine_odd_order, Witness.nine_deletions_change, Witness.ten_deletions_change}
There are primitive perfect squared squares\\
\textup{(a)} of side $110$ and order $22$ with exactly eight odd sides, whose deletion leaves gcd $2$;\\
\textup{(b)} of side $139$ and order $23$ with exactly nine odd sides;\\
\textup{(c)} of side $1026$ and order $29$ with exactly nine sides not divisible by $3$, and of side $316$ and order $24$ with exactly ten. In both, deleting these
sides leaves gcd $3$.\upr

\lead{The idea.} For the prime $2$ we count along rows and columns, whose cells have alternating signs (Section~3). For an odd prime $p$ we look at one axis only.
Draw every height at which a tile begins or ends as a point, and every tile whose side is not divisible by $p$ as an edge
from its lower to its upper height. If $p$ does not divide the side of the board, the board is one more edge, counted negatively.
At each height the signed sides balance modulo~$p$. Over all heights in one residue class they even balance exactly, because a
multiple of $p$ begins and ends in the same class. And no two edges have the same length. A finite search, valid for all odd primes at once,
shows that no graph with these properties comes from eight or fewer tiles. Figure~4 shows one with nine. For $p\ge5$ nine tiles are excluded too, some of the graphs only by the area of the board.
For the modulus $4$ no search is needed. If $4$ divides the board, the balance on one axis and the area modulo $16$ leave only one distribution of eight odd tiles over the residue classes, and in it two tiles have the same side (Theorem~4.3). For the other squares we also use the second axis and the corners of the tiles (Theorem~4.5).

Sections 4 to~6 carry this out. Section~7 treats rectangles, where two deletions are the limit. Section~8
shows by a determinant that large primes need more nonmultiples, and bounds the
factor that any number of deletions can bring into the gcd.
Section~\hyperref[minima]{9} finds the exact minima for $4$ and $5$ by a written reduction and a computer search. Section~\hyperref[open]{10} lists what is open, and Section~\hyperref[lean]{11} says what Lean checks. This paper joins two earlier ones;
Section~\hyperref[lean]{11} has a table of the old numbers.

\subsection*{Prior work}

Brooks, Smith, Stone and Tutte \cite{2} connected these dissections with electrical networks, Duijvestijn
\cite{4} found the smallest perfect squared square, of order $21$,
and Anderson \cite{1} maintains large catalogues.

Anderson's page on parity \cite{1} records that eight odd
tiles is the smallest number seen on even boards and nine on odd boards, with an
argument of DeVincentis modulo $4$. That congruence still allows four odd tiles on an even board and five on an odd one. Brooks, Smith, Stone and
Tutte \cite[(6.22)]{2} proved that at least three sides of a perfect rectangle, divided by their gcd,
are \emph{even}, which is about multiples of $2$, not nonmultiples. Balance at a
height is Kirchhoff's current law in their network; what we add is to read it modulo
$p$, where the multiples of $p$ disappear, and to sum it over residue classes. We
searched arXiv, Hexagon, squaring.net and the web on 22 and 23~December 2026, and found no
earlier statement about deleting tiles or about nonmultiples of $4$ or of an odd prime. We
claim no priority beyond that search. The method of Section~8 is close to Perrier's \cite{16}, and earlier bounds of this kind are due to Conway \cite{14} and Kenyon \cite{11}; see the end of that section. Also,
the proof of Theorem~2.2 is essentially Kanel-Belov's \cite{10}.

\stitle{2}{The model, and reduction to primitive dissections}

Let $W,H$ be positive integers and $S$ a finite set of at least two positive integers.
A dissection of the $W\times H$ board places for each $i\in S$ a square of side $i$
with lower left corner $(x_i,y_i)$, $x_i,y_i\in\{0,1,2,\dots\}$, inside the board, so
that any two squares are separated along one axis and $\sum_{i\in S}i^2=WH$. The
squares then cover the board. Naming a tile by its side makes the sizes distinct.
This is the structure \mbox{\lean{Rect W H S x y}} in Lean, and a square board is
\mbox{\lean{Rect n n S x y}}.

\thm{2.1}{scale, transfer}
Let $g$ be the gcd of the sides of a dissection. There is a primitive dissection of a
$W'\times H'$ board with side set $S'$ such that $W=gW'$, $H=gH'$ and $S=gS'$. For
every finite set $D$ there are such a dissection and a subset $D'\subseteq S'$ with
$|D'|\le|D|$ and $\gcd(S\setminus D)=g\cdot\gcd(S'\setminus D')$.\upr

\pf Each corner coordinate is a sum of sides: walk left, or down, from the tile to the
edge of the board. So everything is divisible by $g$, and dividing by $g$ gives the primitive dissection.
For the second part let $D'=\{j\in S': gj\in D\}$.\pmark

For a set $S$ of sides and an integer $m\ge2$ write
\[
\nm_m(S)=\{\,i\in S: m\nmid i\,\}
\]
for the \emph{nonmultiples} of $m$. In a primitive dissection, deleting a set $D$
leaves all sides divisible by $m$ exactly when $D$ contains $\nm_m(S)$. So the gcd
survives every deletion of $k$ tiles as soon as each prime has more than $k$
nonmultiples, and it is at most doubled if every $m\ge3$ has more than $k$. If the board is a square, so is the board of the primitive dissection. By Theorem~2.1, Theorems 1.1 and~1.3 therefore
follow from Theorem~1.2.

\subsection*{Real coordinates}

The integer model loses nothing.

\thm{2.2}{exists_rect, Packed.rational}
Let a rectangle with real sides $W,H$ be dissected into at least two squares with different real
sides. Then every side is a rational multiple of $W$. There is a real $c>0$ such that $W/c$, $H/c$ and all
the sides divided by $c$ are the board and the side set of a dissection in the integer model.\upr

\pf Let the tiles have sides $s_i$ and lower left corners $(x_i,y_i)$. Suppose that some $s_j$ is not a rational
multiple of $W$. Then there is a $\mathbb Q$-linear map $f$ to $\mathbb Q$, on the rational span of the finitely many coordinates, with $f(W)=0$ and $f(s_j)\ne0$.
For real $t$ move every coordinate $a$ to $a+t\,f(a)$. Since $f$ is additive, tile $i$ is still a square,
now of side $s_i+t\,f(s_i)$, and the rectangle becomes $W\times(H+t\,f(H))$.

That the tiles lie in the rectangle and do not overlap is expressed by finitely many inequalities $a\le b$
between coordinates. If $a=b$, both move together. If $a<b$, the order stays for small $|t|$. So for all small $|t|$ the
moved squares lie in the moved rectangle without overlap, and
\[
\sum_i\bigl(s_i+t\,f(s_i)\bigr)^2\le W\bigl(H+t\,f(H)\bigr).
\]
Add the inequalities for $t$ and $-t$, and use $\sum_i s_i^2=WH$. What is left is $2t^2\sum_i f(s_i)^2\le0$. Hence
$f(s_i)=0$ for every $i$, against $f(s_j)\ne0$.

So $s_i=r_iW$ with rational $r_i$, and $WH=\sum_i s_i^2$ gives $H=W\sum_i r_i^2$. Choose $c>0$ such that $W/c$, $H/c$ and all
$s_i/c$ are integers. Divide all coordinates by $c$ and round the corners down. If $n$ is an integer and $a+n\le b$, then
$\lfloor a\rfloor+n\le\lfloor b\rfloor$, so the tiles stay inside the board and apart. The areas still add
up.\pmark

\fig{2}{
\begin{tikzpicture}[x=1mm,y=1mm]
\begin{scope}[x=1.28mm,y=1.28mm]
\foreach \x/\y/\s in {18/15/7,25/15/8,0/18/14,14/18/4,14/22/10,24/22/1,24/23/9}
  {\filldraw[draw=white,fill=paper,line width=.6pt] (\x,\y) rectangle ++(\s,\s);}
\filldraw[draw=white,fill=sea,line width=.6pt] (0,0) rectangle ++(18,18);
\filldraw[draw=white,fill=sea,line width=.6pt] (18,0) rectangle ++(15,15);
\foreach \x/\y/\s in {0/18/14,14/22/10,25/15/8,24/23/9}
  {\node[inner sep=0pt,font=\sffamily\footnotesize,text=muted] at (\x+\s/2,\y+\s/2) {\s};}
\node[inner sep=0pt,font=\sffamily\footnotesize,text=muted] at (22.3,18.5) {7};
\node[inner sep=0pt,font=\sffamily\bfseries\footnotesize,text=ink] at (8,8) {18};
\node[inner sep=0pt,font=\sffamily\bfseries\footnotesize,text=ink] at (26.5,6) {15};
\draw[clay,line width=1pt,densely dashed] (0,0) rectangle (19.5,19.5);
\draw[clay,line width=1pt,densely dashed] (19.5,0) rectangle (33,13.5);
\draw[ink,line width=.7pt] (0,0) rectangle (33,32);
\draw[clay,line width=.9pt,-{Stealth[length=4pt]}] (16,3.2)--(21.6,3.2);
\end{scope}
\begin{scope}[xshift=76mm,yshift=7mm]
\draw[thinrule,line width=.6pt] (-22,0)--(24,0);
\draw[thinrule,line width=.6pt] (0,-2)--(0,31);
\node[font=\small,text=muted,anchor=north] at (23,-.5) {$t$};
\node[font=\small,text=muted,anchor=north] at (0,-2) {$0$};
\draw[ink,line width=1pt] (-19,8.4)--(19,19.6);
\draw[clay,line width=1pt,densely dashed,domain=-19:19,samples=60] plot (\x,{14+.2947*\x+.035*\x*\x});
\fill[ink] (0,14) circle(.8);
\node[font=\small,text=ink,anchor=west,align=left] at (20,18.6) {rectangle};
\node[font=\small,text=clay,anchor=west] at (20,31) {squares};
\end{scope}
\end{tikzpicture}}{The motion used in the proof by contradiction. Left: the $33\times32$ rectangle of order nine. If $f(18)$ were $1$ and
$f(15)=-1$, the lower left tile would grow, its neighbour would shrink by the same amount, and their common edge would move,
while $W=33$ stays. All other coordinates move too, which is not drawn. Right: the area of the rectangle is
linear in $t$. The total area of the squares is a convex quadratic function that agrees with it at $t=0$, so it is larger on at least one
side of $0$, unless no side changes.}

\lead{A second proof.} Commensurability also follows without any motion. Extend all edges of the tiles to lines across the rectangle, which cuts everything into small rectangles. For an $a\times b$ rectangle consider
$f(a)f(b)$. Since $f$ is additive, the values of the small rectangles add up to the value of each tile and of the whole rectangle. So $\sum_i f(s_i)^2=f(W)f(H)$, and $f(W)=0$ gives $f(s_i)=0$ for all $i$. We put
the motion first because it is the proof that Lean checks: it needs only that the tiles do not overlap, and no subdivision.

\lead{History.} That $W/H$ is rational is a theorem of Dehn \cite{7}; according to \cite{12} he also had the statement for all sides. Brooks, Smith, Stone and Tutte \cite{2} found a proof by
electrical networks. The first proof above is essentially one that Feshchenko, Radchenko, Radzivilovsky and Tantsiura \cite{10} publish, for the ratio $W/H$, as a
private communication of A.~Kanel-Belov. There the motion comes from solving the linear equations
between the sides, with the height fixed, and the same comparison of a quadratic with a linear area ends the proof. The product $f(a)f(b)$ is the area
function in the proof of Hadwiger and Pokrovskii, as presented by Freiling and Rinne \cite{13}.

\stitle{3}{Odd tiles}

Consider a primitive dissection of a $W\times H$ board. Some of its tiles may form a smaller rectangle; the proofs allow this. Let $O$ be the set of its odd sides and $k=|O|$. Since the sides have gcd one, $k>0$.
Odd squares are $1$ modulo $4$ and even squares are $0$, so the area gives
\begin{equation}
k\equiv WH\pmod 4.\tag{3.1}
\end{equation}

\lead{Columns and rows.} A row or column means a strip of unit cells. Give the cells of a column the signs $+1,-1,+1,\ldots$ from
bottom to top. The sum is $H\bmod2$. Even tiles cancel, while each odd tile
contributes the sign of its first cell. Let $C$ be the set of odd sides that meet
a given column, and $R$ the set of those that meet a given row. Then
\begin{equation}
        \sum_{i\in C}(-1)^{y_i}=H\bmod2,\qquad
        \sum_{i\in R}(-1)^{x_i}=W\bmod2.\tag{3.2}
\end{equation}
In particular $|C|\equiv H$ and $|R|\equiv W$ modulo $2$. A row and a column
have at most one tile in common, since such a tile must contain the cell in which they cross.
Thus $|R\cap C|\le 1$.

\lem{3.1}{eight_nonmult_of_dvd}
If $W$ and $H$ are even, a primitive perfect squared rectangle has at least eight odd sides.\upr

\pf By (3.1), $k$ is a multiple of four, so $k\ge4$ and the largest odd tile spans more than one column. By (3.2), each of its two extreme columns meets another
odd tile. No smaller tile can meet both columns, so these two witnesses
are distinct. Likewise the two extreme rows require two distinct witnesses.
No column witness can serve as a row witness, because the row and the column cross in a
cell of the largest odd tile. Thus $k\ge5$, and hence $k\ge8$.\pmark

\vspace{8pt}
\noindent\begin{minipage}[c]{.31\linewidth}
\begin{tikzpicture}[x=.675mm,y=.675mm]
  \foreach \u/\v/\d in {0/23/7,0/0/23,35/27/15,11/39/21}
    {\draw[draw=jade,fill=sea,line width=.5pt] (\u,\v) rectangle ++(\d,\d);
     \node[text=jade,inner sep=0pt,font=\sffamily\bfseries\scriptsize] at (\u+\d/2,\v+\d/2) {\d};}
  \draw[fill=jade,draw=jade] (23,0) rectangle ++(27,27);
  \node[text=white,font=\sffamily\bfseries] at (36.5,13.5) {27};
  \draw[draw=lacquer,line width=.8pt] (23.5,27)--(23.5,39) (7,26.5)--(23,26.5);
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.68\linewidth}
{\small\bd{Figure 3.}\enspace Four witnesses. In the side-110 example, the largest odd tile has side~27.
Its leftmost and rightmost columns meet the tiles of sides~21 and~15.
Its bottom and top rows meet those of sides~23 and~7 (Lean: \lean{Witness.four_witnesses}).
Only these five tiles are shown. The lines continue the two strips
through the omitted tiles.\par}
\end{minipage}\par\vspace{6pt}

\lem{3.2}{eight_nine}
A primitive perfect squared square of odd side $n$ has at least nine odd sides.\upr

\pf Every row and column meets an odd tile, by (3.2). A single odd tile would therefore
fill the board. By (3.1) $k\equiv1$ modulo $4$, so only $k=5$ has to be excluded.

\emph{Triple strips.}
The number of incidences of odd tiles with columns equals the sum
of their sides. The same is true for rows. A column meeting all
five would force every row to meet exactly one, since a row and a column
share at most one tile. The row total would then be $n$ and the column
total at least $n+4$, which is impossible. Interchanging rows and columns
excludes a row meeting all five.
Thus every row and column meets one or three odd tiles. Call a strip
meeting three \emph{triple}. There are equally many triple rows and triple
columns, say $b$ of each, since both totals are $n+2b$.

\emph{Every odd side is at least $b$.}
A triple row and a triple column together meet all five odd tiles, because
their two sets of three share at most one. An odd tile that misses some
triple row must therefore meet every triple column. One that meets every
triple row already has side at least $b$. In either case its side is at
least $b$.

\emph{Two odd sides are at most $b$.} Give the unit cell with lower left corner $(x,y)$ the sign $(-1)^{x+y}$. The sum over a square
is the product of two alternating sums, one for each axis. On the whole board
it is $1$, so
\[
                    \sum_{i\in O}(-1)^{x_i+y_i}=1,
\]
and exactly two of the five odd tiles have a negative sign. For such a tile, one of $x_i,y_i$ is odd. If $y_i$ is odd,
the tile contributes $-1$ in each column it meets. For the sum in (3.2) to be
$+1$, each such column must be triple. Hence $i\le b$. If $x_i$ is odd,
the rows give the same conclusion.

Both tiles now have side exactly $b$, against distinct sides.\pmark

Lemmas 3.1 and~3.2 prove Theorem~1.2(a). The odd sides in Figure~1 are $3,7,13,15,17,21,23,27$ on the left and $1,7,13,15,19,21,27,33,59$ on the right.

\stitle{4}{One axis: signed sides balance}

Forget the horizontal positions. A tile $i$ occupies the heights from $y_i$ to
$y_i+i$, and its side is the difference of the two.

\thm{4.1}{potential}
For every function $\varphi$ of the height with values in a commutative ring,
\[
\sum_{i\in S} i\,\bigl(\varphi(y_i+i)-\varphi(y_i)\bigr)=W\bigl(\varphi(H)-\varphi(0)\bigr).
\]\upr

\pf In each unit row $[r,r+1]$ the tiles have total width $W$. Multiply by
$\varphi(r+1)-\varphi(r)$ and sum over $r$. A tile $i$ contributes its width $i$ in
each of its rows, and the differences telescope.\pmark

Fix an integer $m\ge2$ and choose $\varphi$ to be an indicator function. At a height
$v$, count $+i$ for each tile whose top is at $v$ and $-i$ for each tile whose bottom is
at $v$.

\thm{4.2}{level_law, class_law}
Consider only the tiles that are not multiples of $m$.\\
\textup{(a)} At every height $v$ with $0<v<H$ their signed sides sum to $0$ modulo $m$.
At $v=H$ the sum is $W$ and at $v=0$ it is $-W$, modulo $m$.\\
\textup{(b)} Over all heights in one residue class modulo $m$, their signed sides sum to
exactly $W\varepsilon$ as an integer, where $\varepsilon$ is $1$ if the class contains $H$ but not
$0$, is $-1$ if it contains $0$ but not $H$, and is $0$ otherwise.\upr

\pf (a) Let $\varphi$ be the indicator of the height $v$ in Theorem~4.1 and reduce
modulo $m$; the multiples of $m$ vanish. (b) Let $\varphi$ be the indicator of the
residue class. A tile whose side is a multiple of $m$ starts and ends in the same
class, so its term is $0$ already in the integers.\pmark

Part (b) is the point of the method. Modulo $m$ it would follow from (a), but it holds
exactly, although the multiples of $m$ have been dropped.

\subsection*{Multiples of four}

The first use of the law needs only half a page.

\thm{4.3}{ten_nonmult_four}
If $4$ divides both sides of a primitive perfect squared rectangle, at least ten sides are not multiples of~$4$.\upr

\pf By (3.1) the number of odd sides is a multiple of four, and by Lemma~3.1 it is at least eight. Suppose that at most nine sides are not multiples of~$4$. Then exactly eight are odd, and at most one is
$2$ modulo~$4$. If there were one, the area would be $8+4\equiv4$ modulo~$8$, but $16\mid WH$. So eight sides are odd, and all others are multiples of~$4$.

\emph{Signed sides.} For an odd side $i$ let $s_i=i$ if $i\equiv1\pmod4$ and $s_i=-i$ if $i\equiv3$. So $s_i\equiv1\pmod4$. The heights of the two ends of the tile lie in neighbouring residue classes $r$ and $r+1$ modulo~$4$, and
$s_i$ is the height of the end in class $r+1$ minus that of the end in class~$r$. We say that the tile is in group~$r$. Let $k_r$ be the number of tiles in group~$r$, and $a_r$ the sum of their~$s_i$.

\emph{Balance.} In Theorem~4.2(b) with $m=4$, a tile of group $r-1$ contributes $+s_i$ to the class~$r$, and a tile of group~$r$ contributes $-s_i$. The total is $0$, since $4\mid H$. So $a_{r-1}=a_r$, and all four sums are the same integer~$a$.

\emph{Area.} Since $16\mid(s_i-1)^2$, we have $i^2=s_i^2\equiv2s_i-1\pmod{16}$. The squares of the other sides are $0$ modulo~$16$, and so is $WH$. Adding up gives $0\equiv2\cdot4a-8\pmod{16}$, so $a$ is odd.

\emph{Count.} All $s_i$ are $1$ modulo~$4$, so $k_r\equiv a_r=a\pmod4$. Thus $k_0,\dots,k_3$ are odd, congruent to each other modulo~$4$, and have sum~$8$. If they were $3$ modulo~$4$, the sum would be at least~$12$. So they are $1,1,1,5$ in some order. Two groups with one tile each have the same sum~$a$, so
these two tiles have the same side~$|a|$, a contradiction.\pmark

Different sides are needed. A $4\times4$ board with one tile of side $3$ in a corner and seven of side $1$ has eight odd tiles and no others; the groups have $1,1,1,5$ tiles, and $a=1$.

If $4$ does not divide the side of a square, we also need a law for corners, which uses both axes.

\lem{4.4}{corner_law}
Let $m\ge2$, and let $(a,b)$ be a pair of residue classes modulo $m$. Count the corners of tiles that lie at points congruent to $(a,b)$: lower left and upper right corners as $+1$, lower right and upper left corners as~$-1$. The total is
$\bigl([0]_a-[W]_a\bigr)\bigl([0]_b-[H]_b\bigr)$, where $[v]_c$ is $1$ if $v$ lies in the class $c$ and $0$ otherwise. Tiles whose side is a multiple of $m$ contribute~$0$.\upr

\pf For an integer $x$ let $d_a(x)=[x]_a-[x+1]_a$. Give the unit cell with lower left corner $(x,y)$ the weight $d_a(x)\,d_b(y)$. For a tile the sum of $d_a(x)$ over its columns telescopes to $[x_i]_a-[x_i+i]_a$, and similarly for its rows. The product of the two sums is the contribution of its corners, and it is $0$ if $m\mid i$. The sum over all
cells of the board is the stated product.\pmark

\thm{4.5}{ten_nonmult_four_square}
In a primitive perfect squared square, whatever its side, at least ten sides are not multiples of~$4$.\upr

\pf Let $n$ be the side of the board, and suppose that at most nine sides are not multiples of~$4$. By Theorem~4.3, $4\nmid n$. Define $s_i$, the groups, $k_r$ and $a_r$ for the odd tiles as in the last proof. As there, $i^2\equiv2s_i-1\pmod{16}$ and $k_r\equiv a_r\pmod4$.

\emph{Odd $n$.} By Lemma~3.2 there are nine odd sides, and all others are multiples of~$4$. Let $N=n$ if $n\equiv1\pmod4$ and $N=-n$ if $n\equiv3$. By Theorem~4.2(b) three of the sums $a_r$ are equal to one number~$a$, and the fourth is $a+N$; the fourth group is the one between the two classes of the board, $0$ and~$n$. The area gives
\[ 2N-1\equiv N^2=\sum_i i^2\equiv2(4a+N)-9\pmod{16}, \]
so $a$ is odd. If $a\equiv1\pmod4$, the fourth group has $k\equiv2$, so at least two tiles, and the other three have together at most seven, each a number $\equiv1\pmod4$. So two of them consist of one tile, and these two tiles have the same side~$|a|$, a contradiction. If $a\equiv3\pmod4$, the three groups have three tiles each and the fourth is empty. So $a+N=0$, and in each of the
three groups the sides have sum at least $|a|=n$. Nine different sides with sum at least $3n$ have squares with sum greater than $(3n)^2/9=n^2$, by the Cauchy--Schwarz inequality. This is more than the area.

\emph{$n\equiv2\pmod4$.} The number of odd sides is a multiple of four by (3.1), and at least eight by Lemma~3.1. So it is eight. Since $n^2\equiv4\pmod8$, there is exactly one further nonmultiple of~$4$, a side $t\equiv2\pmod4$. Its ends lie in classes $c$ and $c+2$, with the bottom in class~$c$. As $t^2\equiv n^2\equiv4\pmod{16}$, the area gives
\begin{equation}\label{sumfour}
 a_0+a_1+a_2+a_3\equiv4\pmod8 .
\end{equation}

\emph{Step 1: $c$ is odd.} Theorem~4.2(b) says that $a_{r-1}-a_r$, plus $t$ if $r=c+2$ and minus $t$ if $r=c$, is equal to $n$ for $r=2$, to $-n$ for $r=0$ and to $0$ for $r=1,3$. If $c$ is even, this gives $a_0=a_1=a+n\mp t$ and $a_2=a_3=a$. Here $n\mp t$ is a multiple of~$4$, so by \eqref{sumfour} $a$ is odd. All $k_r$ are congruent to $a$ modulo $4$ and have sum~$8$, so they are $1,1,1,5$ in some order.
Two of the groups with one tile are both among $0,1$ or both among $2,3$. They have the same sum, so their tiles have the same side, a contradiction.

\emph{Step 2: the groups with one tile.} The reflection $y\mapsto n-y$ takes class $r$ to class $2-r$. So we may assume $c=1$, and in the same way that the left side of the tile $t$ lies in class~$1$. Now Theorem~4.2(b) gives
\[ (a_0,a_1,a_2,a_3)=(a+n,\ a+n-t,\ a-t,\ a) . \]
By \eqref{sumfour} $a$ is odd. Modulo $4$ the four numbers are $a+2,a,a+2,a$. Since the $k_r$ have sum $8$, they are $(3,1,3,1)$ or $(1,3,1,3)$. On the horizontal axis there are groups in the same way, with a number $a'$ in place of~$a$. The sum of all $s_i$ is the same for both axes, so $a'=a$. Hence both axes have the same pattern, and a group with one tile on one axis and the group with the same number on the other axis have
tiles with the same signed side. So it is the same tile. Consequently \emph{the numbers of the two groups of an odd tile have the same parity}.

\emph{Step 3: corners.} Use Lemma~4.4 for $m=4$ and the class $(1,1)$. The board contributes~$0$. The tile $t$ has its lower left corner there and no other. So some odd tile $i$ has its lower right or its upper left corner there. Suppose it is the lower right corner. If $i\equiv1\pmod4$, its heights go from class $1$ to $2$ (group~$1$) and its horizontal positions from $0$ to $1$ (group~$0$). If $i\equiv3$, its heights go from class $1$ to $0$ (group~$0$) and its horizontal positions
from $2$ to $1$ (group~$1$). For the upper left corner exchange the axes. In all cases the two numbers have different parity, against Step~2.\pmark

\stitle{5}{Level graphs}

In Sections 5 and~6, $p$ is an odd prime. We turn the last section into a statement about graphs.

\lead{Definition.} A \emph{level graph} for $p$ is a finite graph whose vertices are
nonnegative integers, called \emph{heights}. The \emph{length} of an edge $vw$ is $|v-w|$.
Every edge has weight $\omega=1$, except that one distinguished edge, the \emph{board edge}, may be
present with weight $\omega=-1$. We require:

\entry{1}{Different edges have different lengths.}
\entry{2}{The two ends of an edge are not congruent modulo $p$.}
\entry{3}{\emph{Law at a height.} For every height $v$, the sum of $\omega_{vw}(v-w)$ over the
edges $vw$ at $v$ is $0$ modulo $p$.}
\entry{4}{\emph{Law of a class.} Over all heights $v$ in one residue class modulo $p$, the
sums in (3) add up to exactly $0$.}

Figure~4 shows a level graph for $p=3$ without a board edge.

\fig{4}{\begin{tikzpicture}[x=1mm,y=1mm]
\begin{scope}[x=0.29744mm,y=0.29744mm]
\filldraw[draw=white,fill=paper,line width=0.6pt] (71,0) rectangle ++(72,72);
\node[inner sep=0pt,font=\sffamily\bfseries\footnotesize,text=muted] at (107.0,36.0) {72};
\filldraw[draw=white,fill=paper,line width=0.6pt] (162,52) rectangle ++(33,33);
\node[inner sep=0pt,font=\sffamily\bfseries\footnotesize,text=muted] at (178.5,68.5) {33};
\filldraw[draw=white,fill=paper,line width=0.6pt] (70,72) rectangle ++(69,69);
\node[inner sep=0pt,font=\sffamily\bfseries\footnotesize,text=muted] at (104.5,106.5) {69};
\filldraw[draw=white,fill=paper,line width=0.6pt] (139,76) rectangle ++(9,9);
\node[inner sep=0pt,font=\sffamily\bfseries\tiny,text=muted] at (143.5,80.5) {9};
\filldraw[draw=white,fill=jade,line width=0.6pt] (0,0) rectangle ++(71,71);
\node[inner sep=0pt,font=\sffamily\bfseries\footnotesize,text=white] at (35.5,35.5) {71};
\filldraw[draw=white,fill=jade,line width=0.6pt] (143,0) rectangle ++(52,52);
\node[inner sep=0pt,font=\sffamily\bfseries\footnotesize,text=white] at (169.0,26.0) {52};
\filldraw[draw=white,fill=jade,line width=0.6pt] (143,52) rectangle ++(19,19);
\node[inner sep=0pt,font=\sffamily\bfseries\scriptsize,text=white] at (152.5,61.5) {19};
\filldraw[draw=white,fill=jade,line width=0.6pt] (0,71) rectangle ++(70,70);
\node[inner sep=0pt,font=\sffamily\bfseries\footnotesize,text=white] at (35.0,106.0) {70};
\filldraw[draw=white,fill=jade,line width=0.6pt] (70,71) rectangle ++(1,1);
\filldraw[draw=white,fill=jade,line width=0.6pt] (143,71) rectangle ++(5,5);
\filldraw[draw=white,fill=jade,line width=0.6pt] (148,71) rectangle ++(14,14);
\node[inner sep=0pt,font=\sffamily\bfseries\tiny,text=white] at (155.0,78.0) {14};
\filldraw[draw=white,fill=jade,line width=0.6pt] (139,72) rectangle ++(4,4);
\filldraw[draw=white,fill=jade,line width=0.6pt] (139,85) rectangle ++(56,56);
\node[inner sep=0pt,font=\sffamily\bfseries\footnotesize,text=white] at (167.0,113.0) {56};
\draw[ink,line width=0.7pt] (0,0) rectangle (195,141);
\end{scope}
\node[anchor=south east,font=\sffamily\scriptsize,text=muted] at (66.70,43.94) {height};
\node[anchor=south west,font=\sffamily\scriptsize,text=muted] at (114.00,43.94) {signed sum at this height};
\draw[jade,line width=.35pt] (58.40,0.000) -- (60.50,0.000);
\draw[jade,solid,line width=1pt] (67.00,0.000) -- (113.00,0.000);
\node[fill=white,inner sep=1pt,anchor=east,font=\sffamily\scriptsize,text=jade] at (66.70,0.000) {0};
\node[anchor=west,font=\scriptsize,text=jade] at (114.00,0.000) {$-71-52=-123$};
\draw[lacquer,line width=.35pt] (58.40,15.467) -- (60.50,6.990);
\draw[lacquer,dash pattern=on 5pt off 2pt,line width=1pt] (67.00,6.990) -- (113.00,6.990);
\node[fill=white,inner sep=1pt,anchor=east,font=\sffamily\scriptsize,text=lacquer] at (66.70,6.990) {52};
\node[anchor=west,font=\scriptsize,text=lacquer] at (114.00,6.990) {$52-19=33$};
\draw[plum,line width=.35pt] (58.40,21.118) -- (60.50,13.979);
\draw[plum,dash pattern=on 1.2pt off 1.8pt,line width=1pt] (67.00,13.979) -- (113.00,13.979);
\node[fill=white,inner sep=1pt,anchor=east,font=\sffamily\scriptsize,text=plum] at (66.70,13.979) {71};
\node[anchor=west,font=\scriptsize,text=plum] at (114.00,13.979) {$71+19-70-14-5-1=0$};
\draw[jade,line width=.35pt] (58.40,21.415) -- (60.50,20.969);
\draw[jade,solid,line width=1pt] (67.00,20.969) -- (113.00,20.969);
\node[fill=white,inner sep=1pt,anchor=east,font=\sffamily\scriptsize,text=jade] at (66.70,20.969) {72};
\node[anchor=west,font=\scriptsize,text=jade] at (114.00,20.969) {$1-4=-3$};
\draw[lacquer,line width=.35pt] (58.40,22.605) -- (60.50,27.959);
\draw[lacquer,dash pattern=on 5pt off 2pt,line width=1pt] (67.00,27.959) -- (113.00,27.959);
\node[fill=white,inner sep=1pt,anchor=east,font=\sffamily\scriptsize,text=lacquer] at (66.70,27.959) {76};
\node[anchor=west,font=\scriptsize,text=lacquer] at (114.00,27.959) {$5+4=9$};
\draw[lacquer,line width=.35pt] (58.40,25.282) -- (60.50,34.949);
\draw[lacquer,dash pattern=on 5pt off 2pt,line width=1pt] (67.00,34.949) -- (113.00,34.949);
\node[fill=white,inner sep=1pt,anchor=east,font=\sffamily\scriptsize,text=lacquer] at (66.70,34.949) {85};
\node[anchor=west,font=\scriptsize,text=lacquer] at (114.00,34.949) {$14-56=-42$};
\draw[jade,line width=.35pt] (58.40,41.938) -- (60.50,41.938);
\draw[jade,solid,line width=1pt] (67.00,41.938) -- (113.00,41.938);
\node[fill=white,inner sep=1pt,anchor=east,font=\sffamily\scriptsize,text=jade] at (66.70,41.938) {141};
\node[anchor=west,font=\scriptsize,text=jade] at (114.00,41.938) {$70+56=126$};
\draw[ink,line width=.8pt] (69.56,0.000) -- (69.56,13.979);
\fill[ink] (69.56,0.000) circle (.55) (69.56,13.979) circle (.55);
\node[fill=white,inner sep=.8pt,font=\sffamily\scriptsize,text=ink] at (69.56,3.495) {71};
\draw[ink,line width=.8pt] (74.67,0.000) -- (74.67,6.990);
\fill[ink] (74.67,0.000) circle (.55) (74.67,6.990) circle (.55);
\node[fill=white,inner sep=.8pt,font=\sffamily\scriptsize,text=ink] at (74.67,3.495) {52};
\draw[ink,line width=.8pt] (79.78,6.990) -- (79.78,13.979);
\fill[ink] (79.78,6.990) circle (.55) (79.78,13.979) circle (.55);
\node[fill=white,inner sep=.8pt,font=\sffamily\scriptsize,text=ink] at (79.78,10.485) {19};
\draw[ink,line width=.8pt] (84.89,13.979) -- (84.89,41.938);
\fill[ink] (84.89,13.979) circle (.55) (84.89,41.938) circle (.55);
\node[fill=white,inner sep=.8pt,font=\sffamily\scriptsize,text=ink] at (84.89,17.474) {70};
\draw[ink,line width=.8pt] (90.00,13.979) -- (90.00,20.969);
\fill[ink] (90.00,13.979) circle (.55) (90.00,20.969) circle (.55);
\node[fill=white,inner sep=.8pt,font=\sffamily\scriptsize,text=ink] at (90.00,17.474) {1};
\draw[ink,line width=.8pt] (95.11,13.979) -- (95.11,27.959);
\fill[ink] (95.11,13.979) circle (.55) (95.11,27.959) circle (.55);
\node[fill=white,inner sep=.8pt,font=\sffamily\scriptsize,text=ink] at (95.11,17.474) {5};
\draw[ink,line width=.8pt] (100.22,13.979) -- (100.22,34.949);
\fill[ink] (100.22,13.979) circle (.55) (100.22,34.949) circle (.55);
\node[fill=white,inner sep=.8pt,font=\sffamily\scriptsize,text=ink] at (100.22,17.474) {14};
\draw[ink,line width=.8pt] (105.33,20.969) -- (105.33,27.959);
\fill[ink] (105.33,20.969) circle (.55) (105.33,27.959) circle (.55);
\node[fill=white,inner sep=.8pt,font=\sffamily\scriptsize,text=ink] at (105.33,24.464) {4};
\draw[ink,line width=.8pt] (110.44,34.949) -- (110.44,41.938);
\fill[ink] (110.44,34.949) circle (.55) (110.44,41.938) circle (.55);
\node[fill=white,inner sep=.8pt,font=\sffamily\scriptsize,text=ink] at (110.44,38.444) {56};
\end{tikzpicture}}{The two laws at work for $m=3$. Left: the $195\times141$ rectangle that
sits inside the perfect squared square of side $1026$. Its nine tiles not divisible by
$3$ are green; the small ones without a label have sides $1$, $4$ and $5$. Middle: the
heights where green tiles begin or end, spread out evenly, with one vertical edge for
each green tile; dots mark its two ends. Right: the signed sides at each height, tops
positive and bottoms negative. Every sum is a multiple of $3$. The colour and the dashing of a line
show the residue of the height modulo $3$. Class $0$ (solid; heights $0,72,141$) has total $-123-3+126=0$, class $1$
(dashed; heights $52,76,85$) has total $33+9-42=0$, and class $2$ (dotted; height $71$) has total $0$.}

\lem{5.1}{net_zero, net_one}
\textup{(a)} If $p$ divides both sides of a board, the nonmultiples of $p$, each drawn as an
edge from $y_i$ to $y_i+i$, form a level graph without a board edge.\\
\textup{(b)} On a square board of side $n$ with $p\nmid n$, these edges together with the board
edge from $0$ to $n$ form a level graph.\upr

\pf The signed side of a tile at its end $v$ is $v-w$, where $w$ is its other end. In case
(a) the right-hand sides in Theorem~4.2 vanish, since $p\mid W$ and the heights $0$ and $H$
lie in the same class. In case (b) $W=H=n$, and the board edge contributes $-n$ at the
height $n$ and $+n$ at $0$, which cancels the right-hand sides. It is longer than every
tile, so (1) still holds.\pmark

\thm{5.2}{nine_le_of_net, ten_le_of_net}
For an odd prime $p$, a level graph with at least one edge has at least nine edges if it
has no board edge, and at least ten if it has one, counting the board edge.\upr

In both cases at least nine tiles. Since a primitive dissection has at least one
nonmultiple of $p$, Lemma~5.1 and Theorem~5.2 give the bound for odd primes:

\thm{5.3}{nine_nonmult_of_dvd, nine_nonmult_of_not_dvd}
Let $p$ be an odd prime. If $p$ divides both sides of a primitive perfect squared
rectangle, at least nine sides are not multiples of $p$. The same holds for a perfect
squared square of side $n$ with $p\nmid n$, primitive or not.\upr

\stitle{6}{Why small level graphs do not exist}

\lem{6.1}{Net.two_le, Net.three_le}
In a level graph, every height that meets an edge meets at least two, and the heights of
a residue class that meets an edge have at least three edge ends between them.\upr

\pf A single edge $vw$ at $v$ would give $v-w\equiv0$, against (2). In a class, a single
edge end would give an edge of length $0$. Two ends belong to two different edges, by (2),
of lengths $a$ and $b$, and the law reads $\pm a\pm b=0$. So $a=b$, against (1).\pmark

\lead{By hand: more than four edges.} A graph with an edge has at least two classes, by
(2), and so at least six edge ends. With three or four edges there are at most eight ends,
hence exactly two classes $X$ and $Y$, and every edge joins $X$ to $Y$. Two edges never
join the same two heights, by (1).

With three edges, each class has three ends, and at least two at each of its heights, so
it is a single height. All three edges join the same two heights, which is impossible.

With four edges, each class has four ends and so at most two heights. If one class
were a single height, it would need four different neighbours in the other. So
$X=\{a,a'\}$, $Y=\{b,b'\}$, and the graph is the cycle in Figure~5. Let $d\not\equiv0$ be the
residue of $X$ minus that of $Y$. If $a'$ is not on the board edge, the law at $a'$ says
$2d\equiv0$, impossible for odd $p$. If there is a board edge, we can name it $ab$, and
then $a'$ is not on it.

\fig{5}{\begin{tikzpicture}[x=1mm,y=1mm,every node/.style={font=\small}]
\foreach \ox/\w in {0/1,58/-1}{
\begin{scope}[xshift=\ox mm]
\draw[jade,line width=1pt] (0,20)--(34,20) (0,13)--(34,13);
\draw[lacquer,line width=1pt] (0,5)--(34,5) (0,-2)--(34,-2);
\node[left,text=jade] at (0,20) {$a$}; \node[left,text=jade] at (0,13) {$a'$};
\node[left,text=lacquer] at (0,5) {$b$}; \node[left,text=lacquer] at (0,-2) {$b'$};
\foreach \x/\s/\t in {13/20/-2,21/13/5,29/13/-2}{
 \draw[ink,line width=.8pt] (\x,\s)--(\x,\t); \fill[ink] (\x,\s) circle(.6) (\x,\t) circle(.6);}
\end{scope}}
\draw[ink,line width=.8pt] (5,20)--(5,5); \fill[ink] (5,20) circle(.6) (5,5) circle(.6);
\draw[ink,line width=.8pt,densely dashed] (63,20)--(63,5); \fill[ink] (63,20) circle(.6) (63,5) circle(.6);
\node[anchor=west,align=left] at (36,9) {};
\node[anchor=north,text=muted,align=center] at (17,-5) {no board edge:\\[-1pt] $a+a'=b+b'$};
\node[anchor=north,text=muted,align=center] at (75,-5) {board edge $ab$ (dashed):\\[-1pt] $a'=b'$};
\end{tikzpicture}}{The only candidate with four edges. Below each graph is what the law of
the class $\{a,a'\}$ says over the integers. On the left it gives $a-b=b'-a'$, two edges of
equal length; on the right two heights coincide.}

The laws of the classes, which are equations between integers, rule out the same cycle
without using that $p$ is odd. Without a board edge the law of $X$ says $a+a'=b+b'$, so
two edges have equal length. With the board edge $ab$ it says $a'=b'$. The search below ends
every surviving case in one of these two ways.

\lead{The search.} For up to eight edges without a board edge, and up to nine with one, the
same reasoning is a finite search, carried out for all odd primes at once. It starts from
one edge, the board edge if there is one. It then takes the known heights in the order in which
they were found. For each it tries all ways to attach edges, to heights already known or to
new ones, and assigns each new height to a known residue class or to a new one. When a
height is finished, its law (3) becomes a linear relation between the residues of the
classes. A branch stops when

\entry{a}{the relations force two different classes to have the same residue, or}
\entry{b}{Lemma~6.1 already demands more edge ends than the allowed number of edges has.}

The prime is not fixed in advance. The relations have integer coefficients, and eliminating
with a pivot $c$ is valid unless $p\mid c$. If all prime factors of the pivot are at most $47$, the
search follows two kinds of branches, $p$ equal to one of those factors and $p$ different from all of
them. Otherwise the relation is left out, which can only make the search longer.

When no known height is left, the graph found so far is closed. Two things are then checked.
First, if there are no further edges, the laws (4) of all classes, solved over the integers,
force two heights to coincide or two edges to have equal length, so the graph is not a level
graph. Second, there may be further components. Law (4) then sums over all of them, so the
first check does not exclude this case, and the search continues with a new component as long
as edges are left. No branch survives, which is Theorem~5.2.

\lead{How Lean checks it.} The search is an ordinary recursive function. One theorem,
\lean{go_sound}, says that if it returns \emph{true} then no level graph with at most the given number of
edges extends the given partial graph, for any odd prime; its proof follows the paragraphs above. Two more, \lean{parts_zero} and
\lean{parts_one}, say that it does return \emph{true} for eight edges without and nine with
the board edge. Those are evaluated by the Lean kernel itself, in $17$ and $29$ parts to
limit memory, and \lean{parts_sound} joins the parts. No external program is trusted.

\subsection*{Ten for primes from five on}

\thm{6.2}{ten_nonmult_rect, ten_nonmult}
Let $p\ge5$ be prime. If $p$ divides both sides of a primitive perfect squared rectangle, at least ten sides are not multiples of $p$. The same holds for every
primitive perfect squared square, whether or not $p$ divides its side.\upr

\pf The same search runs again, now with $p\ne3$ known besides $p\ne2$, and with one more edge: up to nine without a board edge, and up to ten with it. Without a
board edge no branch survives. With it some graphs with nine tiles do. Let $n$ be the side of the board. In each of the surviving graphs the residue classes can be given values
from $\{0,1,2,3\}$ such that the values at the two ends of the board differ by $3$, and those at the two ends of a tile by at most $1$. Let $\varphi(v)$ be the value of the class of the height $v$, and $0$ if
the class is not in the graph. Then Theorem~4.1 gives, up to the sign of $\varphi$,
\[
3n=\sum_i i\,\bigl(\varphi(y_i+i)-\varphi(y_i)\bigr)\le\sum_i i,
\]
where the sums are over the nine nonmultiples, because the multiples of $p$ contribute $0$. By the Cauchy--Schwarz inequality $9n^2\le9\sum_i i^2$, with equality only for equal sides. The sides
are different, so their squares have a sum greater than the area $n^2$ of the board, which is impossible.\pmark

By a count outside Lean, this search visits $194{,}798$ states without the board edge and $542{,}205$ with it. For Lean it is cut into $94$ and $247$ parts.

\lead{End of the proofs.} Theorem~1.2(a) is proved in Section~3, and Theorem~6.2 contains (c). Part (d) is Theorem~4.5. For (b), a square is $0$ or $1$
modulo $3$ according to whether $3$ divides its side, so $\sum i^2=n^2$ gives
\[
|\nm_3(S)|\equiv n^2 \pmod 3 .
\]
By Theorem~5.3 the number is at least nine. If $3\nmid n$ it is also $1$ modulo $3$, hence at least ten.
So every prime has at least eight nonmultiples. A modulus $m\ge3$ is divisible by $4$ or by an odd prime, whose nonmultiples are also nonmultiples of~$m$, so it has at least nine; a multiple of $4$ has at least ten.
With Theorem~2.1 this proves Theorems 1.1 and~1.3. The examples of Theorem~1.4 attain the bounds in (a) and (b).\pmark

By Theorem~1.2(c), nine deletions cannot bring a prime $p\ge5$ into the gcd either. They can bring in $3$, by Theorem~1.4(c). So nine deletions multiply the gcd by a number $2^a3^b$ with $a\le1$. By Theorem~9.2, which needs a computation outside Lean, it is $1$, $2$ or~$3$.

\lead{The examples for $p=3$.} The square of side $316$ is in Figure~6. The square of side $1026$ is number
1026a in the catalogue of compound squares \cite{1}: sixteen tiles, all multiples of $3$, surround
the $195\times141$ rectangle of Figure~4, whose tiles not divisible by $3$ are
$1,4,5,14,19,52,56,70,71$ (\lean{Witness.surrounded}; the sums in Figure~4 are \lean{Witness.level_sums}). That rectangle is a primitive dissection with both sides divisible
by $3$, so the first bound of Theorem~5.3 is attained for $p=3$ (\lean{Witness.nine_rect}).

\noindent\begin{minipage}{\linewidth}
\begin{minipage}[c]{62mm}\centering
\begin{tikzpicture}[x=0.17089mm,y=0.17089mm]
\filldraw[draw=white,fill=paper,line width=0.6pt] (172,0) rectangle ++(144,144);
\node[inner sep=0pt,font=\sffamily\bfseries\footnotesize,text=muted] at (244.0,72.0) {144};
\filldraw[draw=white,fill=paper,line width=0.6pt] (0,172) rectangle ++(78,78);
\node[inner sep=0pt,font=\sffamily\bfseries\footnotesize,text=muted] at (39.0,211.0) {78};
\filldraw[draw=white,fill=paper,line width=0.6pt] (78,172) rectangle ++(57,57);
\node[inner sep=0pt,font=\sffamily\bfseries\footnotesize,text=muted] at (106.5,200.5) {57};
\filldraw[draw=white,fill=paper,line width=0.6pt] (135,209) rectangle ++(36,36);
\node[inner sep=0pt,font=\sffamily\bfseries\scriptsize,text=muted] at (153.0,227.0) {36};
\filldraw[draw=white,fill=paper,line width=0.6pt] (223,223) rectangle ++(93,93);
\node[inner sep=0pt,font=\sffamily\bfseries\footnotesize,text=muted] at (269.5,269.5) {93};
\filldraw[draw=white,fill=paper,line width=0.6pt] (78,229) rectangle ++(33,33);
\node[inner sep=0pt,font=\sffamily\bfseries\scriptsize,text=muted] at (94.5,245.5) {33};
\filldraw[draw=white,fill=paper,line width=0.6pt] (111,229) rectangle ++(24,24);
\node[inner sep=0pt,font=\sffamily\bfseries\tiny,text=muted] at (123.0,241.0) {24};
\filldraw[draw=white,fill=paper,line width=0.6pt] (0,250) rectangle ++(66,66);
\node[inner sep=0pt,font=\sffamily\bfseries\footnotesize,text=muted] at (33.0,283.0) {66};
\filldraw[draw=white,fill=paper,line width=0.6pt] (66,250) rectangle ++(12,12);
\filldraw[draw=white,fill=paper,line width=0.6pt] (111,253) rectangle ++(9,9);
\filldraw[draw=white,fill=paper,line width=0.6pt] (120,253) rectangle ++(15,15);
\filldraw[draw=white,fill=paper,line width=0.6pt] (168,258) rectangle ++(3,3);
\filldraw[draw=white,fill=paper,line width=0.6pt] (66,262) rectangle ++(54,54);
\node[inner sep=0pt,font=\sffamily\bfseries\footnotesize,text=muted] at (93.0,289.0) {54};
\filldraw[draw=white,fill=paper,line width=0.6pt] (120,268) rectangle ++(48,48);
\node[inner sep=0pt,font=\sffamily\bfseries\scriptsize,text=muted] at (144.0,292.0) {48};
\filldraw[draw=white,fill=jade,line width=0.6pt] (0,0) rectangle ++(172,172);
\node[inner sep=0pt,font=\sffamily\bfseries\footnotesize,text=white] at (86.0,86.0) {172};
\filldraw[draw=white,fill=jade,line width=0.6pt] (172,144) rectangle ++(65,65);
\node[inner sep=0pt,font=\sffamily\bfseries\footnotesize,text=white] at (204.5,176.5) {65};
\filldraw[draw=white,fill=jade,line width=0.6pt] (237,144) rectangle ++(79,79);
\node[inner sep=0pt,font=\sffamily\bfseries\footnotesize,text=white] at (276.5,183.5) {79};
\filldraw[draw=white,fill=jade,line width=0.6pt] (135,172) rectangle ++(37,37);
\node[inner sep=0pt,font=\sffamily\bfseries\scriptsize,text=white] at (153.5,190.5) {37};
\filldraw[draw=white,fill=jade,line width=0.6pt] (171,209) rectangle ++(52,52);
\node[inner sep=0pt,font=\sffamily\bfseries\scriptsize,text=white] at (197.0,235.0) {52};
\filldraw[draw=white,fill=jade,line width=0.6pt] (223,209) rectangle ++(14,14);
\filldraw[draw=white,fill=jade,line width=0.6pt] (135,245) rectangle ++(23,23);
\node[inner sep=0pt,font=\sffamily\bfseries\tiny,text=white] at (146.5,256.5) {23};
\filldraw[draw=white,fill=jade,line width=0.6pt] (158,245) rectangle ++(13,13);
\filldraw[draw=white,fill=jade,line width=0.6pt] (158,258) rectangle ++(10,10);
\filldraw[draw=white,fill=jade,line width=0.6pt] (168,261) rectangle ++(55,55);
\node[inner sep=0pt,font=\sffamily\bfseries\footnotesize,text=white] at (195.5,288.5) {55};
\draw[ink,line width=0.7pt] (0,0) rectangle (316,316);
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{82mm}
{\small\bd{Figure 6.}\enspace The perfect squared square 316A, of side $316$ and order $24$ \cite{1}. Its ten tiles not
divisible by $3$ are green. Their sides are $10,13,14,23,37,52,55,65,79,172$; those of sides $10$, $13$ and $14$ carry no label.\par}
\end{minipage}
\end{minipage}\par\vspace{6pt}

\stitle{7}{Rectangles}

For rectangles whose sides are not both divisible by $p$, and not congruent, far fewer
nonmultiples can suffice.

\thm{7.1}{three_nonmult, delete_two}
In a primitive perfect squared rectangle every modulus $m\ge2$ fails to divide at least
three sides. Deleting at most two tiles from a perfect squared rectangle never changes the
gcd of the sides.\upr

\pf The tiles that meet a vertical line have total side $H$, and those that meet a
horizontal line have total side $W$, so modulo $m$ the same is true of the nonmultiples
alone. Let $E=\nm_m(S)$, which is not empty.

If $E=\{a\}$, then $a$ meets some vertical line, so $H\equiv a\not\equiv0$ and $a$ meets every
vertical line. Likewise it meets every horizontal line, so it is the whole board, against
$|S|\ge2$.

If $E=\{a,b\}$, take vertical lines that contain no tile edge. The sum over the nonmultiples
meeting such a line is $0$, $a$, $b$ or $a+b$, and modulo $m$ it is the same for all lines.
Since $a,b\not\equiv0$, neither $0$ nor $a+b$ is congruent to $a$ or to $b$. So either every
line meets both tiles or neither, and then their horizontal shadows are equal, against
$a\ne b$; or every line meets exactly one, and the shadows are adjacent intervals that
fill the width. The same holds for the vertical shadows. Say $a$ is at the left. A
horizontal line through $b$ does not meet $a$, so all tiles to the left of $b$ on it are
multiples of $m$. Their total width is $a$. So $m\mid a$, a contradiction.

The second statement follows from the first by Theorem~2.1.\pmark

\thm{7.2}{Witness.sharp_two, Witness.three_deletions_change}
Bouwkamp's $259\times261$ rectangle \cite{3} is primitive and has exactly three odd sides,
$1$, $129$ and $131$. Deleting them leaves gcd $2$.\upr

\begin{center}
\begin{minipage}{50mm}\centering
\begin{tikzpicture}[x=0.16858mm,y=0.16858mm]
\filldraw[draw=white,fill=paper,line width=0.6pt] (0,131) rectangle ++(130,130);
\node[inner sep=0pt,font=\sffamily\bfseries\footnotesize,text=muted] at (65.0,196.0) {130};
\filldraw[draw=white,fill=paper,line width=0.6pt] (131,0) rectangle ++(72,72);
\node[inner sep=0pt,font=\sffamily\bfseries\footnotesize,text=muted] at (167.0,36.0) {72};
\filldraw[draw=white,fill=paper,line width=0.6pt] (131,72) rectangle ++(60,60);
\node[inner sep=0pt,font=\sffamily\bfseries\footnotesize,text=muted] at (161.0,102.0) {60};
\filldraw[draw=white,fill=paper,line width=0.6pt] (191,72) rectangle ++(28,28);
\node[inner sep=0pt,font=\sffamily\bfseries\tiny,text=muted] at (205.0,86.0) {28};
\filldraw[draw=white,fill=paper,line width=0.6pt] (191,100) rectangle ++(32,32);
\node[inner sep=0pt,font=\sffamily\bfseries\scriptsize,text=muted] at (207.0,116.0) {32};
\filldraw[draw=white,fill=paper,line width=0.6pt] (203,0) rectangle ++(56,56);
\node[inner sep=0pt,font=\sffamily\bfseries\footnotesize,text=muted] at (231.0,28.0) {56};
\filldraw[draw=white,fill=paper,line width=0.6pt] (203,56) rectangle ++(16,16);
\node[inner sep=0pt,font=\sffamily\bfseries\tiny,text=muted] at (211.0,64.0) {16};
\filldraw[draw=white,fill=paper,line width=0.6pt] (219,56) rectangle ++(40,40);
\node[inner sep=0pt,font=\sffamily\bfseries\scriptsize,text=muted] at (239.0,76.0) {40};
\filldraw[draw=white,fill=paper,line width=0.6pt] (219,96) rectangle ++(4,4);
\filldraw[draw=white,fill=paper,line width=0.6pt] (223,96) rectangle ++(36,36);
\node[inner sep=0pt,font=\sffamily\bfseries\scriptsize,text=muted] at (241.0,114.0) {36};
\filldraw[draw=white,fill=jade,line width=0.6pt] (0,0) rectangle ++(131,131);
\node[inner sep=0pt,font=\sffamily\bfseries\footnotesize,text=white] at (65.5,65.5) {131};
\filldraw[draw=white,fill=jade,line width=0.6pt] (130,131) rectangle ++(1,1);
\filldraw[draw=white,fill=jade,line width=0.6pt] (130,132) rectangle ++(129,129);
\node[inner sep=0pt,font=\sffamily\bfseries\footnotesize,text=white] at (194.5,196.5) {129};
\draw[ink,line width=0.7pt] (0,0) rectangle (259,261);
\end{tikzpicture}
\end{minipage}\hspace{6mm}
\begin{minipage}{80mm}
{\small\bd{Figure 7.}\enspace Bouwkamp's rectangle of order
$13$, with its odd tiles in green. The tile of side $1$ lies between the two large ones. It
contradicts Lemma~6 of \cite{8}, which says that a set of sides with exactly three odd
members cannot tile any rectangle.\par}
\end{minipage}
\end{center}

Between these extremes the answer depends on the two sides modulo $p$.

\thm{7.3}{eight_nonmult_of_dvd, ten_nonmult_four, six_nonmult_rect, card_mod_three, five_nonmult_of_three}
Consider a primitive perfect squared rectangle.\\
\textup{(a)} If $m\ge2$ divides both $W$ and $H$, at least eight sides are not multiples of $m$, and at least ten if $m=4$.\\
\textup{(b)} If $p\ge5$ is prime and $W\equiv H\pmod p$, at least six sides are not multiples of $p$.\\
\textup{(c)} The number of sides not divisible by $3$ is congruent to $WH$ modulo $3$, and
there are at least five of them.\upr

The congruence in (c) needs no primitivity. For (a) let $p$ be the smallest prime factor of $m$: Theorem~5.3 gives nine if $p$ is odd, and Lemma~3.1 gives eight if $p=2$. The case $m=4$ is Theorem~4.3, and it gives ten for every multiple $m$ of~$4$. So for $m\ge3$ there are always at least nine, and eight is attained only for $m=2$, by the square of side~$110$.
The proof of (b) is not repeated here: Lean checks it (\texttt{TileGcd/Five.lean}), and version~3 of this paper
\cite[Sections 4 and 7]{5} writes it out. The congruence in (c) is the argument at the end of
Section~6. By Theorem~7.1 it leaves only three nonmultiples, if $3\mid WH$, or four, if $WH\equiv1\pmod3$, to be excluded. Lean does this in \texttt{TileGcd/Three.lean}; we do not write it out.

\Needspace{9\baselineskip}
Explicit rectangles bound the minimum over all primitive rectangles from above:

\begin{center}
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}cccl@{}}
\toprule
$p$ & nonmultiples & board & Lean name (\texttt{TileGcd.Witness})\\
\midrule
$2$ & $3$ & $259\times261$, order $13$ & \lean{sharp_two}\\
$3$ & $5$ & $781\times680$, order $15$ & \lean{witness_three}\\
$5$ & $6$ & $54117\times82078$, order $25$ & \lean{witness_five}\\
$7$ & $7$ & $33\times32$, order $9$ & \lean{witness_seven}\\
$11$ & $8$ & $69\times61$, order $9$ & \lean{witness_eleven}\\
\bottomrule
\end{tabular}
\end{center}

The first row attains Theorem~7.1. The second attains (c). So the minimum over all primitive rectangles is three for $p=2$ and five for $p=3$.
In the last three rows $W\not\equiv H\pmod p$, so they say nothing about the sharpness of (b).

\subsection*{Squares and rectangles}

The lower bounds of Theorem~7.3(a) are proved for rectangles, and examples are much easier to find among rectangles. Nothing is lost by this:

\thm{7.4}{least_nonmult}
Let $m\ge2$. The least number of nonmultiples of $m$ in a primitive perfect squared square whose side is divisible by $m$ is equal to the least number in a primitive perfect squared rectangle with both sides divisible by $m$.\upr

\pf A square is a rectangle, so one inequality is clear. For the other let a primitive perfect $W\times H$ rectangle $R$ with $m\mid W$, $m\mid H$ and $k$ nonmultiples be given. Let $S$ be a large multiple of $m$. Choose multiples $a,b$ of $m$ with $|a-S/2|,|b-S/2|\le W+H+m$ and $a+W<S$, $b+H<S$, and put $c=S-W-a$, $d=S-H-b$.
Place $R$ in the square of side $S$ with its lower left corner at $(a,b)$, and extend its sides like a pinwheel. The rest of the square consists of four rectangles
\[ (a+W)\times b,\qquad c\times(b+H),\qquad (W+c)\times d,\qquad a\times(H+d). \]
All these sides are divisible by $m$ and equal to $S/2+O(W+H+m)$. Divide the four rectangles by $m$. By the filling lemma \cite[Lemma~1]{17} with $N=\lfloor S/(2m)\rfloor$ and $X=\varnothing$ they can be tiled at once by different squares, if $S$ is large, and all sides are at least $N^{0.995}$. Multiply by $m$. The new tiles are different multiples of $m$, larger
than all tiles of $R$ if $S$ is large. So the square of side $S$ is perfect, it has $k$ nonmultiples, and its sides have gcd $1$, because those of $R$ do. \pmark

So the two sets of possible numbers are equal, not only their minima. They are not empty: for every $m$ there are such squares, for example with a unit square in place of~$R$ (then one adds that square in the same way). In Lean the new tiles avoid those of $R$ because the filling lemma gets a set $X$ of forbidden sides.

\lead{Example.} The rectangle $1040\times1048$ has a perfect dissection of order $18$ with sides
\[ 4,20,29,33,37,70,72,78,92,112,132,150,257,273,298,477,485,563 .\]
Its gcd is $1$, and exactly twelve sides are not divisible by $4$: $29$, $33$, $37$, $70$, $78$, $150$, $257$, $273$, $298$, $477$, $485$, $563$. With lower left corner after the side, the tiles are
$563\,(0,0)$, $477\,(563,0)$, $92\,(563,477)$, $112\,(655,477)$, $273\,(767,477)$, $485\,(0,563)$, $78\,(485,563)$, $72\,(563,569)$, $20\,(635,569)$, $132\,(635,589)$, $150\,(485,641)$, $70\,(635,721)$, $33\,(705,721)$, $29\,(738,721)$, $4\,(738,750)$, $298\,(742,750)$, $37\,(705,754)$, $257\,(485,791)$.
So some primitive perfect squared square with side divisible by $4$ has exactly twelve nonmultiples of $4$.
By Theorem~4.3 the least number is therefore ten, eleven or twelve. All this is verified in Lean (\lean{least_nonmult_four}, \lean{Witness.twelve_four_rect}, \lean{Witness.twelve_four_square}). By Theorem~9.1, which is not in Lean, it is twelve.

\stitle{8}{Large primes}

The bound ten does not grow with $p$. We now prove a bound that does. In this section equal tiles are allowed.

\thm{8.1}{modulus_bound_rect, prime_le_rect, delete_factor_le_rect}
Let a $W\times H$ rectangle be dissected into finitely many squares with integer sides and corners; equal squares are allowed. Let $g$ be the gcd of all sides, $m\ge2$ an integer, and $k$ the number of tiles, counted with multiplicity, whose side is not divisible by $m$.
Suppose that $m$ divides $W$, or $H$, or the side of at least one tile.\\
\textup{(a)} There is an integer $D$ with $0<D\le\binom k{\lfloor k/2\rfloor}$ and $m\mid Dg$.\\
\textup{(b)} If $m=p$ is a prime that does not divide all sides, then $p\le\binom k{\lfloor k/2\rfloor}<2^k$.\\
\textup{(c)} Deleting $d$ tiles, but not all, from any dissected rectangle multiplies the gcd of the sides by at most $\binom d{\lfloor d/2\rfloor}$.\upr

\lead{The idea.} Move the vertical and the horizontal lines of the dissection so that every tile stays a square. Only a change of scale can do this. If the lines may move only by an amount that depends on their position modulo $m$, then a multiple of $m$ keeps its size, and nothing can move at all.
So a certain system of linear equations, one for each nonmultiple, has only the zero solution over the real numbers. Modulo $m$ the positions themselves are a solution. Hence $m$ divides a determinant, up to $g$, and the determinant is small.

\lem{8.2 (RIGIDITY)}{Packed.rigid}
Let the tiles have sides $s_i>0$ and lower left corners $(x_i,y_i)$. Let $\mathcal X$ be the set of all numbers $0$, $W$, $x_i$, $x_i+s_i$, and $\mathcal Y$ the set of all $0$, $H$, $y_i$, $y_i+s_i$. Let $f:\mathcal X\to\mathbb R$ and $h:\mathcal Y\to\mathbb R$ satisfy $f(0)=h(0)=0$ and
\begin{equation}\label{staysquare}
 f(x_i+s_i)-f(x_i)=h(y_i+s_i)-h(y_i)\qquad\text{for every tile }i.
\end{equation}
Then there is a real $\lambda$ with $f(x)=\lambda x$ on $\mathcal X$ and $h(y)=\lambda y$ on $\mathcal Y$.

\pf Subtract $\lambda x$ from $f$ and $\lambda y$ from $h$, where $\lambda=f(W)/W$. Condition \eqref{staysquare} stays true, and now $f(W)=0$. We show that $f=0$ and $h=0$. Let $z_i$ be the common value in \eqref{staysquare}. For real $t$ move each $x\in\mathcal X$ to $x+tf(x)$ and each $y\in\mathcal Y$ to $y+th(y)$. By \eqref{staysquare} tile $i$ is again
a square, of side $s_i+tz_i$, in a rectangle $W\times(H+th(H))$. That tiles lie in the rectangle and do not overlap is expressed by finitely many inequalities $a\le b$ between elements of $\mathcal X$ or of $\mathcal Y$. If $a=b$, both move together; if $a<b$, the order stays for small $|t|$. So for small $|t|$ the moved tiles still lie in the rectangle without overlap, and
\[ \sum_i(s_i+tz_i)^2\ \le\ W\bigl(H+t\,h(H)\bigr). \]
Add the inequalities for $t$ and $-t$ and use $\sum_is_i^2=WH$. This leaves $2t^2\sum_iz_i^2\le0$, so all $z_i=0$.

Now $f(x_i+s_i)=f(x_i)$ for every tile. From a point of $\mathcal X$ walk to the left through tiles, always from the right side of a tile to its left side, until $x=0$: this is possible, since on the left of the left side of a tile, and of the line $x=W$, there is again a tile that ends there. So $f=0$. In the same way $h=0$. \pmark

\textit{Proof of Theorem 8.1.}\ \emph{The matrix.} Let $\overline{\mathcal X}$ be the set of nonzero residue classes modulo $m$ that contain elements of $\mathcal X$, and $\overline{\mathcal Y}$ the same for $\mathcal Y$. Let $A$ be the integer matrix with one row for each nonmultiple $i$ and one column for each element of $\overline{\mathcal X}$ and of $\overline{\mathcal Y}$. Applied to a pair of functions $(f,h)$ on
$\overline{\mathcal X}$ and $\overline{\mathcal Y}$, extended by $f(0)=h(0)=0$, it gives in row $i$
\[ f(x_i+s_i)-f(x_i)-h(y_i+s_i)+h(y_i) ,\]
where every argument stands for its residue class.

\emph{Its columns are independent.} Let $A(f,h)=0$ for real $f,h$. Regard $f$ and $h$ as functions on $\mathcal X$ and $\mathcal Y$. Then \eqref{staysquare} holds for the nonmultiples. It holds for the other tiles too, with $0$ on both sides. By Lemma~8.2, $f(x)=\lambda x$ and $h(y)=\lambda y$. If $m$ divides $s_i$, then $\lambda s_i=f(x_i+s_i)-f(x_i)=0$. If $m\mid W$, then $\lambda W=f(W)=f(0)=0$, and likewise for $H$.
In each case $\lambda=0$, so $f=0$ and $h=0$.

\emph{A small determinant.} So the number $c$ of columns is at most $k$, and some $c$ rows form a square matrix $B$ with $\det B\ne0$. Let $D=|\det B|$, with $D=1$ if $c=0$. Let $a$ be the number of columns of $B$ that belong to $\overline{\mathcal X}$. Expand $\det B$ by Laplace's rule along these $a$ columns: it is a sum of $\binom ca$ products, each of an $a\times a$ minor of the left part and a $(c-a)\times(c-a)$ minor of the
right part. In the left part every row has at most one entry $1$, at most one entry $-1$, and otherwise zeros; the same holds in the right part. Every minor of such a matrix is $0$, $1$ or $-1$: if some row has at most one nonzero entry, expand along it; otherwise all rows have sum $0$. Hence $D\le\binom ca\le\binom c{\lfloor c/2\rfloor}\le\binom k{\lfloor k/2\rfloor}$.

\emph{Divisibility.} Let $v$ be the integer vector of the residues themselves, the class of $x$ at $x$ and the class of $y$ at $y$. In row $i$ of $Av$ stands $s_i-s_i\equiv0\pmod m$. So $Bv\equiv0$, and multiplication by the adjugate matrix of $B$ gives $Dv\equiv0\pmod m$. Hence $m\mid Dx$ for every $x\in\mathcal X$, so $m\mid D\bigl((x_i+s_i)-x_i\bigr)=Ds_i$ for every tile, and $m\mid Dg$. This is (a).

(b) Here $p\nmid g$, so $p\mid D$. The set of nonmultiples is not empty, so $\binom k{\lfloor k/2\rfloor}<2^k$.

(c) Let $m$ be the gcd of the remaining sides. If $m=1$, there is nothing to prove. Otherwise $m$ divides the side of at least one tile, and at most $d$ tiles are nonmultiples of $m$. By (a), $m/g$ divides some $D$ with $0<D\le\binom d{\lfloor d/2\rfloor}$. \pmark

\lead{The Lean proof} has the same steps. For the determinant it does not use Laplace's rule: it splits every row into its two parts and expands over the choice of parts. A choice contributes $0$ unless exactly $a$ rows take the first part, and otherwise $0$ or $\pm1$. Version~6 of this paper had weaker statements, for example the bound $\binom k{\lfloor k/2\rfloor}^2$ for a prime that divides a tile of a rectangle but neither $W$ nor~$H$; their proofs in Lean count spanning trees and remain in the project.
We also computed the matrix exactly for $26$ perfect rectangles of orders $9$ to $21$ and all $m$ that satisfy the hypothesis, $1446$ pairs, in $1014$ of which $m$ divides neither $W$ nor~$H$. The columns were always independent, and the determinant satisfied the bound and the divisibility.

\lead{What it adds.} Since $\binom{10}5=252$, a prime $p>252$ that divides $W$, $H$ or a tile of a primitive perfect squared rectangle has at least eleven nonmultiples. For squares and smaller primes Theorem~1.2 is as good or better. For eight deletions (c) gives only the factor
$\binom84=70$, where Theorem~1.3 gives~$2$; the interest of (c) is in many deletions, and in rectangles.

\lead{The hypothesis.} It was used only to get $\lambda=0$. It is enough that two different elements of $\mathcal X$, or of $\mathcal Y$, are congruent modulo $m$. Some hypothesis is needed: if $m$ is larger than $W$ and $H$, all tiles count and $m$ is arbitrary.

\lead{How good is it?} If equal tiles are allowed, the bound is attained for $k=2$ by two unit squares side by side ($p=2$), and for $k=3$ by the $3\times2$ rectangle with tiles $2,1,1$ ($p=3$). The bound in (c) is attained for $d=2$ by the same rectangle, where deleting the two unit squares gives the factor~$2$, and for $d=3$ by the $4\times3$ rectangle with tiles $3,1,1,1$, factor~$3$. The logarithm is the right order: for $m\ge3$, Kenyon \cite{11} tiles the $(m-1)\times m$ rectangle with fewer than
$2+C\log_2m$ integer squares, for a constant $C$. Their gcd is $1$ and $m$ divides one side of the board. We know no such family of perfect squared rectangles.

\lead{Credit.} Conway proved in 1964 \cite{14}, as reported in \cite{12}, that a dissection of a $p\times q$ rectangle into integer squares whose sides have gcd one has at least $\log_2\max\{p,q\}$ tiles. Kenyon \cite{11} gave a proof by spanning trees for rectangles in lowest terms. Fomin \cite{15} proved that a planar multigraph with $n$ edges has at most
$\tau^n$ spanning trees with $\tau\approx1.8637$, which improves Conway's bound. Perrier \cite{16} encodes a tiling by $n$ squares in a matrix with two blocks, one for each axis. He proves that its kernel has dimension one, by the
area function of the second proof of Theorem~2.2, and derives from the total unimodularity of the blocks that the least common denominator of the sides is at most~$2^n$. Lemma~8.2 is his theorem on the kernel in other words, here with a proof by motion like that of Theorem~2.2, and the determinant step is also as in his paper. That the minors are $0$ or $\pm1$ is well known.
These results count all tiles. What is added here is that the lines move only as functions of their residues modulo~$m$. Then only the nonmultiples of $m$ count, and the deletion factor in (c) follows. We did not find these statements in the literature, but our
search was limited, and we make no claim of priority. We do not know whether Fomin's constant can replace the $2$ in $2^k$.

\stitle{9}{Exact minima for four and five}\label{minima}

Theorem~1.2 gives at least ten nonmultiples of $4$, and at least ten of every prime $p\ge5$. Here we determine the exact minimum for $4$ and $5$, and for $7$ if $7\nmid n$, and decide what nine deletions can do. \emph{Nothing in this section is verified in Lean.} Theorem~9.3 has a written proof; Theorems 9.1 and~9.2 also need computer searches. All squares are primitive and perfect, and $n$ is the side of the board.

\cathm{9.1}
The least number of sides not divisible by $m$ in a primitive perfect squared square of side $n$ is as follows; a range means that the exact value is open.
\begin{center}\small\begin{tabular}{@{}lcccccc@{}}\toprule
$m$ & $4$ & $5$ & $7$ & $11$ & $13$ & prime $p\ge17$\\\midrule
$m\mid n$ & $12$ & $14$ & $14$ or $15$ & $14$ to $16$ & $14$ or $15$ & at least $15$\\
$m\nmid n$ & $11$ & $12$ & $13$ & $13$ to $17$ & at least $14$ & at least $15$\\\bottomrule
\end{tabular}\end{center}
The lower bounds for $m\mid n$ hold for all primitive perfect squared rectangles with both sides divisible by $m$.\upr

For $m=2$ the values are $8$ and $9$, for $m=3$ they are $9$ and $10$ (Theorem~1.2, in Lean).

\cathm{9.2}
\textup{(a)} Deleting nine tiles from a perfect squared square multiplies the gcd by $1$, $2$ or $3$, and each of these occurs.\\
\textup{(b)} Deleting at most ten tiles never multiplies the gcd by a multiple of $4$; eleven can multiply it by~$4$.\\
\textup{(c)} Deleting at most eleven tiles never multiplies the gcd by a multiple of a prime $p\ge5$; twelve can multiply it by~$5$.\upr

Parts (b) and (c) follow from Theorem~9.1, since a set of deleted tiles leaves only multiples of $m$ exactly when it contains all nonmultiples.

\subsection*{Two new squares}

In a tiling only the nonmultiples of $m$ matter. We keep them and unite the other tiles to rectangles whose sides are divisible by~$m$. Such a \emph{skeleton} can be much smaller than the square.

\fig{8}{\begin{tikzpicture}[x=0.6666667mm,y=0.6666667mm]
\filldraw[draw=white,fill=sea,line width=0.6pt] (71,41) rectangle ++(40,70);
\filldraw[draw=white,fill=sea,line width=0.6pt] (0,76) rectangle ++(35,35);
\filldraw[draw=white,fill=sea,line width=0.6pt] (34,50) rectangle ++(15,25);
\filldraw[draw=white,fill=sea,line width=0.6pt] (42,28) rectangle ++(15,15);
\filldraw[draw=white,fill=sea,line width=0.6pt] (49,43) rectangle ++(10,10);
\filldraw[draw=white,fill=jade,line width=0.6pt] (0,0) rectangle ++(42,42);
\filldraw[draw=white,fill=jade,line width=0.6pt] (0,42) rectangle ++(34,34);
\filldraw[draw=white,fill=jade,line width=0.6pt] (34,42) rectangle ++(8,8);
\filldraw[draw=white,fill=jade,line width=0.6pt] (34,75) rectangle ++(1,1);
\filldraw[draw=white,fill=jade,line width=0.6pt] (35,75) rectangle ++(36,36);
\filldraw[draw=white,fill=jade,line width=0.6pt] (42,0) rectangle ++(28,28);
\filldraw[draw=white,fill=jade,line width=0.6pt] (42,43) rectangle ++(7,7);
\filldraw[draw=white,fill=jade,line width=0.6pt] (49,53) rectangle ++(22,22);
\filldraw[draw=white,fill=jade,line width=0.6pt] (57,28) rectangle ++(13,13);
\filldraw[draw=white,fill=jade,line width=0.6pt] (57,41) rectangle ++(2,2);
\filldraw[draw=white,fill=jade,line width=0.6pt] (59,41) rectangle ++(12,12);
\filldraw[draw=white,fill=jade,line width=0.6pt] (70,0) rectangle ++(41,41);
\node[inner sep=0pt,font=\sffamily\footnotesize,text=muted] at (91.0,76.0) {40$\times$70};
\node[inner sep=0pt,font=\sffamily\footnotesize,text=muted] at (17.5,93.5) {35$\times$35};
\node[inner sep=0pt,font=\sffamily\footnotesize,text=muted] at (41.5,62.5) {15$\times$25};
\node[inner sep=0pt,font=\sffamily\footnotesize,text=muted] at (49.5,35.5) {15$\times$15};
\node[inner sep=0pt,font=\sffamily\tiny,text=muted] at (54.0,48.0) {10$\times$10};
\node[inner sep=0pt,font=\sffamily\footnotesize,text=white] at (21.0,21.0) {42};
\node[inner sep=0pt,font=\sffamily\footnotesize,text=white] at (17.0,59.0) {34};
\node[inner sep=0pt,font=\sffamily\footnotesize,text=white] at (38.0,46.0) {8};
\node[inner sep=0pt,font=\sffamily\footnotesize,text=white] at (53.0,93.0) {36};
\node[inner sep=0pt,font=\sffamily\footnotesize,text=white] at (56.0,14.0) {28};
\node[inner sep=0pt,font=\sffamily\footnotesize,text=white] at (45.5,46.5) {7};
\node[inner sep=0pt,font=\sffamily\footnotesize,text=white] at (60.0,64.0) {22};
\node[inner sep=0pt,font=\sffamily\footnotesize,text=white] at (63.5,34.5) {13};
\node[inner sep=0pt,font=\sffamily\footnotesize,text=white] at (65.0,47.0) {12};
\node[inner sep=0pt,font=\sffamily\footnotesize,text=white] at (90.5,20.5) {41};
\draw[ink,line width=0.7pt] (0,0) rectangle (111,111);
\end{tikzpicture}%
\hfill%
\begin{tikzpicture}[x=0.5522388mm,y=0.5522388mm]
\filldraw[draw=white,fill=sea,line width=0.6pt] (91,97) rectangle ++(8,8);
\filldraw[draw=white,fill=sea,line width=0.6pt] (51,105) rectangle ++(12,4);
\filldraw[draw=white,fill=sea,line width=0.6pt] (114,74) rectangle ++(20,60);
\filldraw[draw=white,fill=sea,line width=0.6pt] (0,0) rectangle ++(60,96);
\filldraw[draw=white,fill=jade,line width=0.6pt] (0,96) rectangle ++(38,38);
\filldraw[draw=white,fill=jade,line width=0.6pt] (38,96) rectangle ++(13,13);
\filldraw[draw=white,fill=jade,line width=0.6pt] (38,109) rectangle ++(25,25);
\filldraw[draw=white,fill=jade,line width=0.6pt] (51,96) rectangle ++(9,9);
\filldraw[draw=white,fill=jade,line width=0.6pt] (60,0) rectangle ++(74,74);
\filldraw[draw=white,fill=jade,line width=0.6pt] (60,74) rectangle ++(31,31);
\filldraw[draw=white,fill=jade,line width=0.6pt] (63,105) rectangle ++(29,29);
\filldraw[draw=white,fill=jade,line width=0.6pt] (91,74) rectangle ++(23,23);
\filldraw[draw=white,fill=jade,line width=0.6pt] (92,105) rectangle ++(7,7);
\filldraw[draw=white,fill=jade,line width=0.6pt] (92,112) rectangle ++(22,22);
\filldraw[draw=white,fill=jade,line width=0.6pt] (99,97) rectangle ++(15,15);
\node[inner sep=0pt,font=\sffamily\scriptsize,text=muted] at (95.0,101.0) {8$\times$8};
\node[inner sep=0pt,font=\sffamily\tiny,text=muted] at (57.0,107.0) {12$\times$4};
\node[inner sep=0pt,font=\sffamily\footnotesize,text=muted] at (124.0,104.0) {20$\times$60};
\node[inner sep=0pt,font=\sffamily\footnotesize,text=muted] at (30.0,48.0) {60$\times$96};
\node[inner sep=0pt,font=\sffamily\footnotesize,text=white] at (19.0,115.0) {38};
\node[inner sep=0pt,font=\sffamily\footnotesize,text=white] at (44.5,102.5) {13};
\node[inner sep=0pt,font=\sffamily\footnotesize,text=white] at (50.5,121.5) {25};
\node[inner sep=0pt,font=\sffamily\footnotesize,text=white] at (55.5,100.5) {9};
\node[inner sep=0pt,font=\sffamily\footnotesize,text=white] at (97.0,37.0) {74};
\node[inner sep=0pt,font=\sffamily\footnotesize,text=white] at (75.5,89.5) {31};
\node[inner sep=0pt,font=\sffamily\footnotesize,text=white] at (77.5,119.5) {29};
\node[inner sep=0pt,font=\sffamily\footnotesize,text=white] at (102.5,85.5) {23};
\node[inner sep=0pt,font=\sffamily\scriptsize,text=white] at (95.5,108.5) {7};
\node[inner sep=0pt,font=\sffamily\footnotesize,text=white] at (103.0,123.0) {22};
\node[inner sep=0pt,font=\sffamily\footnotesize,text=white] at (106.5,104.5) {15};
\draw[ink,line width=0.7pt] (0,0) rectangle (134,134);
\end{tikzpicture}%
}{Two skeletons, with the nonmultiples in green. Left: a square of side $111$ cut into twelve different squares, none divisible by $5$, and five rectangles with sides divisible by~$5$. Right: a square of side $134$ cut into eleven different squares, none divisible by $4$, and four rectangles with sides divisible by~$4$. The two tiny unlabelled pieces on the left are the squares $1$ (above the square~$34$) and $2$ (above the square~$13$).}

Enlarge the skeleton by a factor prime to $m$ and dissect every rectangle into different multiples of~$m$. The result is a perfect squared square with the same number of nonmultiples:

\entry{$\bullet$}{factor $748$, side $83{,}028=111\cdot748$, $78$ tiles, exactly twelve not divisible by $5$; here $n\equiv3\pmod5$;}
\entry{$\bullet$}{factor $531$, side $71{,}154=134\cdot531$, $97$ tiles, exactly eleven not divisible by $4$; here $n\equiv2\pmod4$.}

\fig{9}{\begin{tikzpicture}[x=0.0008913mm,y=0.0008913mm]
\filldraw[draw=white,fill=jade,line width=0.3pt] (0,0) rectangle ++(31416,31416);
\filldraw[draw=white,fill=jade,line width=0.3pt] (0,31416) rectangle ++(25432,25432);
\filldraw[draw=white,fill=sea,line width=0.3pt] (0,56848) rectangle ++(26180,26180);
\filldraw[draw=white,fill=jade,line width=0.3pt] (25432,31416) rectangle ++(5984,5984);
\filldraw[draw=white,fill=sea,line width=0.3pt] (25432,37400) rectangle ++(4080,4080);
\filldraw[draw=white,fill=sea,line width=0.3pt] (25432,41480) rectangle ++(5340,5340);
\filldraw[draw=white,fill=sea,line width=0.3pt] (25432,46820) rectangle ++(5280,5280);
\filldraw[draw=white,fill=sea,line width=0.3pt] (25432,52100) rectangle ++(4000,4000);
\filldraw[draw=white,fill=jade,line width=0.3pt] (25432,56100) rectangle ++(748,748);
\filldraw[draw=white,fill=jade,line width=0.3pt] (26180,56100) rectangle ++(26928,26928);
\filldraw[draw=white,fill=sea,line width=0.3pt] (29432,52100) rectangle ++(1280,1280);
\filldraw[draw=white,fill=sea,line width=0.3pt] (29432,53380) rectangle ++(2720,2720);
\filldraw[draw=white,fill=sea,line width=0.3pt] (29512,37400) rectangle ++(1620,1620);
\filldraw[draw=white,fill=sea,line width=0.3pt] (29512,39020) rectangle ++(840,840);
\filldraw[draw=white,fill=sea,line width=0.3pt] (29512,39860) rectangle ++(900,900);
\filldraw[draw=white,fill=sea,line width=0.3pt] (29512,40760) rectangle ++(720,720);
\filldraw[draw=white,fill=sea,line width=0.3pt] (30232,40760) rectangle ++(180,180);
\filldraw[draw=white,fill=sea,line width=0.3pt] (30232,40940) rectangle ++(540,540);
\filldraw[draw=white,fill=sea,line width=0.3pt] (30352,39020) rectangle ++(780,780);
\filldraw[draw=white,fill=sea,line width=0.3pt] (30352,39800) rectangle ++(60,60);
\filldraw[draw=white,fill=sea,line width=0.3pt] (30412,39800) rectangle ++(1140,1140);
\filldraw[draw=white,fill=sea,line width=0.3pt] (30712,46820) rectangle ++(2800,2800);
\filldraw[draw=white,fill=sea,line width=0.3pt] (30712,49620) rectangle ++(2460,2460);
\filldraw[draw=white,fill=sea,line width=0.3pt] (30712,52080) rectangle ++(1300,1300);
\filldraw[draw=white,fill=sea,line width=0.3pt] (30772,40940) rectangle ++(5880,5880);
\filldraw[draw=white,fill=sea,line width=0.3pt] (31132,37400) rectangle ++(1980,1980);
\filldraw[draw=white,fill=sea,line width=0.3pt] (31132,39380) rectangle ++(420,420);
\filldraw[draw=white,fill=jade,line width=0.3pt] (31416,0) rectangle ++(20944,20944);
\filldraw[draw=white,fill=sea,line width=0.3pt] (31416,20944) rectangle ++(11220,11220);
\filldraw[draw=white,fill=jade,line width=0.3pt] (31416,32164) rectangle ++(5236,5236);
\filldraw[draw=white,fill=sea,line width=0.3pt] (31552,39380) rectangle ++(1560,1560);
\filldraw[draw=white,fill=sea,line width=0.3pt] (32012,52080) rectangle ++(1160,1160);
\filldraw[draw=white,fill=sea,line width=0.3pt] (32012,53240) rectangle ++(140,140);
\filldraw[draw=white,fill=sea,line width=0.3pt] (32152,53240) rectangle ++(1020,1020);
\filldraw[draw=white,fill=sea,line width=0.3pt] (32152,54260) rectangle ++(1840,1840);
\filldraw[draw=white,fill=sea,line width=0.3pt] (33112,37400) rectangle ++(3540,3540);
\filldraw[draw=white,fill=sea,line width=0.3pt] (33172,49620) rectangle ++(340,340);
\filldraw[draw=white,fill=sea,line width=0.3pt] (33172,49960) rectangle ++(3480,3480);
\filldraw[draw=white,fill=sea,line width=0.3pt] (33172,53440) rectangle ++(820,820);
\filldraw[draw=white,fill=sea,line width=0.3pt] (33512,46820) rectangle ++(3140,3140);
\filldraw[draw=white,fill=sea,line width=0.3pt] (33992,53440) rectangle ++(2660,2660);
\filldraw[draw=white,fill=sea,line width=0.3pt] (36652,32164) rectangle ++(7480,7480);
\filldraw[draw=white,fill=jade,line width=0.3pt] (36652,39644) rectangle ++(16456,16456);
\filldraw[draw=white,fill=jade,line width=0.3pt] (42636,20944) rectangle ++(9724,9724);
\filldraw[draw=white,fill=jade,line width=0.3pt] (42636,30668) rectangle ++(1496,1496);
\filldraw[draw=white,fill=jade,line width=0.3pt] (44132,30668) rectangle ++(8976,8976);
\filldraw[draw=white,fill=jade,line width=0.3pt] (52360,0) rectangle ++(30668,30668);
\filldraw[draw=white,fill=sea,line width=0.3pt] (53108,30668) rectangle ++(6215,6215);
\filldraw[draw=white,fill=sea,line width=0.3pt] (53108,36883) rectangle ++(5940,5940);
\filldraw[draw=white,fill=sea,line width=0.3pt] (53108,42823) rectangle ++(10120,10120);
\filldraw[draw=white,fill=sea,line width=0.3pt] (53108,52943) rectangle ++(14245,14245);
\filldraw[draw=white,fill=sea,line width=0.3pt] (53108,67188) rectangle ++(15840,15840);
\filldraw[draw=white,fill=sea,line width=0.3pt] (59048,36883) rectangle ++(1760,1760);
\filldraw[draw=white,fill=sea,line width=0.3pt] (59048,38643) rectangle ++(4180,4180);
\filldraw[draw=white,fill=sea,line width=0.3pt] (59323,30668) rectangle ++(4730,4730);
\filldraw[draw=white,fill=sea,line width=0.3pt] (59323,35398) rectangle ++(1485,1485);
\filldraw[draw=white,fill=sea,line width=0.3pt] (60808,35398) rectangle ++(3245,3245);
\filldraw[draw=white,fill=sea,line width=0.3pt] (63228,38643) rectangle ++(5775,5775);
\filldraw[draw=white,fill=sea,line width=0.3pt] (63228,44418) rectangle ++(8525,8525);
\filldraw[draw=white,fill=sea,line width=0.3pt] (64053,30668) rectangle ++(7975,7975);
\filldraw[draw=white,fill=sea,line width=0.3pt] (67353,52943) rectangle ++(6930,6930);
\filldraw[draw=white,fill=sea,line width=0.3pt] (67353,59873) rectangle ++(5115,5115);
\filldraw[draw=white,fill=sea,line width=0.3pt] (67353,64988) rectangle ++(2200,2200);
\filldraw[draw=white,fill=sea,line width=0.3pt] (68948,67188) rectangle ++(605,605);
\filldraw[draw=white,fill=sea,line width=0.3pt] (68948,67793) rectangle ++(1155,1155);
\filldraw[draw=white,fill=sea,line width=0.3pt] (68948,68948) rectangle ++(14080,14080);
\filldraw[draw=white,fill=sea,line width=0.3pt] (69003,38643) rectangle ++(3025,3025);
\filldraw[draw=white,fill=sea,line width=0.3pt] (69003,41668) rectangle ++(2750,2750);
\filldraw[draw=white,fill=sea,line width=0.3pt] (69553,64988) rectangle ++(2255,2255);
\filldraw[draw=white,fill=sea,line width=0.3pt] (69553,67243) rectangle ++(550,550);
\filldraw[draw=white,fill=sea,line width=0.3pt] (70103,67243) rectangle ++(1705,1705);
\filldraw[draw=white,fill=sea,line width=0.3pt] (71753,41668) rectangle ++(11275,11275);
\filldraw[draw=white,fill=sea,line width=0.3pt] (71808,64988) rectangle ++(3960,3960);
\filldraw[draw=white,fill=sea,line width=0.3pt] (72028,30668) rectangle ++(11000,11000);
\filldraw[draw=white,fill=sea,line width=0.3pt] (72468,59873) rectangle ++(1815,1815);
\filldraw[draw=white,fill=sea,line width=0.3pt] (72468,61688) rectangle ++(3300,3300);
\filldraw[draw=white,fill=sea,line width=0.3pt] (74283,52943) rectangle ++(8745,8745);
\filldraw[draw=white,fill=sea,line width=0.3pt] (75768,61688) rectangle ++(7260,7260);
\draw[ink,line width=0.7pt] (0,0) rectangle (83028,83028);
\end{tikzpicture}%
\hfill%
\begin{tikzpicture}[x=0.0010400mm,y=0.0010400mm]
\filldraw[draw=white,fill=sea,line width=0.3pt] (0,0) rectangle ++(12708,12708);
\filldraw[draw=white,fill=sea,line width=0.3pt] (0,12708) rectangle ++(15696,15696);
\filldraw[draw=white,fill=sea,line width=0.3pt] (0,28404) rectangle ++(12420,12420);
\filldraw[draw=white,fill=sea,line width=0.3pt] (0,40824) rectangle ++(10152,10152);
\filldraw[draw=white,fill=jade,line width=0.3pt] (0,50976) rectangle ++(20178,20178);
\filldraw[draw=white,fill=sea,line width=0.3pt] (10152,40824) rectangle ++(2268,2268);
\filldraw[draw=white,fill=sea,line width=0.3pt] (10152,43092) rectangle ++(7884,7884);
\filldraw[draw=white,fill=sea,line width=0.3pt] (12420,28404) rectangle ++(5400,5400);
\filldraw[draw=white,fill=sea,line width=0.3pt] (12420,33804) rectangle ++(3672,3672);
\filldraw[draw=white,fill=sea,line width=0.3pt] (12420,37476) rectangle ++(5616,5616);
\filldraw[draw=white,fill=sea,line width=0.3pt] (12708,0) rectangle ++(6912,6912);
\filldraw[draw=white,fill=sea,line width=0.3pt] (12708,6912) rectangle ++(3276,3276);
\filldraw[draw=white,fill=sea,line width=0.3pt] (12708,10188) rectangle ++(2520,2520);
\filldraw[draw=white,fill=sea,line width=0.3pt] (15228,10188) rectangle ++(2052,2052);
\filldraw[draw=white,fill=sea,line width=0.3pt] (15228,12240) rectangle ++(468,468);
\filldraw[draw=white,fill=sea,line width=0.3pt] (15696,12240) rectangle ++(16164,16164);
\filldraw[draw=white,fill=sea,line width=0.3pt] (15984,6912) rectangle ++(1980,1980);
\filldraw[draw=white,fill=sea,line width=0.3pt] (15984,8892) rectangle ++(1296,1296);
\filldraw[draw=white,fill=sea,line width=0.3pt] (16092,33804) rectangle ++(1728,1728);
\filldraw[draw=white,fill=sea,line width=0.3pt] (16092,35532) rectangle ++(1944,1944);
\filldraw[draw=white,fill=sea,line width=0.3pt] (17280,8892) rectangle ++(1008,1008);
\filldraw[draw=white,fill=sea,line width=0.3pt] (17280,9900) rectangle ++(2340,2340);
\filldraw[draw=white,fill=sea,line width=0.3pt] (17820,28404) rectangle ++(5292,5292);
\filldraw[draw=white,fill=sea,line width=0.3pt] (17820,33696) rectangle ++(1836,1836);
\filldraw[draw=white,fill=sea,line width=0.3pt] (17964,6912) rectangle ++(1656,1656);
\filldraw[draw=white,fill=sea,line width=0.3pt] (17964,8568) rectangle ++(324,324);
\filldraw[draw=white,fill=sea,line width=0.3pt] (18036,35532) rectangle ++(1620,1620);
\filldraw[draw=white,fill=sea,line width=0.3pt] (18036,37152) rectangle ++(13824,13824);
\filldraw[draw=white,fill=sea,line width=0.3pt] (18288,8568) rectangle ++(1332,1332);
\filldraw[draw=white,fill=sea,line width=0.3pt] (19620,0) rectangle ++(12240,12240);
\filldraw[draw=white,fill=sea,line width=0.3pt] (19656,33696) rectangle ++(3456,3456);
\filldraw[draw=white,fill=jade,line width=0.3pt] (20178,50976) rectangle ++(6903,6903);
\filldraw[draw=white,fill=jade,line width=0.3pt] (20178,57879) rectangle ++(13275,13275);
\filldraw[draw=white,fill=sea,line width=0.3pt] (23112,28404) rectangle ++(8748,8748);
\filldraw[draw=white,fill=jade,line width=0.3pt] (27081,50976) rectangle ++(4779,4779);
\filldraw[draw=white,fill=sea,line width=0.3pt] (27081,55755) rectangle ++(844,844);
\filldraw[draw=white,fill=sea,line width=0.3pt] (27081,56599) rectangle ++(1280,1280);
\filldraw[draw=white,fill=sea,line width=0.3pt] (27925,55755) rectangle ++(524,524);
\filldraw[draw=white,fill=sea,line width=0.3pt] (27925,56279) rectangle ++(320,320);
\filldraw[draw=white,fill=sea,line width=0.3pt] (28245,56279) rectangle ++(204,204);
\filldraw[draw=white,fill=sea,line width=0.3pt] (28245,56483) rectangle ++(116,116);
\filldraw[draw=white,fill=sea,line width=0.3pt] (28361,56483) rectangle ++(88,88);
\filldraw[draw=white,fill=sea,line width=0.3pt] (28361,56571) rectangle ++(1308,1308);
\filldraw[draw=white,fill=sea,line width=0.3pt] (28449,55755) rectangle ++(816,816);
\filldraw[draw=white,fill=sea,line width=0.3pt] (29265,55755) rectangle ++(412,412);
\filldraw[draw=white,fill=sea,line width=0.3pt] (29265,56167) rectangle ++(404,404);
\filldraw[draw=white,fill=sea,line width=0.3pt] (29669,56167) rectangle ++(8,8);
\filldraw[draw=white,fill=sea,line width=0.3pt] (29669,56175) rectangle ++(428,428);
\filldraw[draw=white,fill=sea,line width=0.3pt] (29669,56603) rectangle ++(1276,1276);
\filldraw[draw=white,fill=sea,line width=0.3pt] (29677,55755) rectangle ++(420,420);
\filldraw[draw=white,fill=sea,line width=0.3pt] (30097,55755) rectangle ++(848,848);
\filldraw[draw=white,fill=sea,line width=0.3pt] (30945,55755) rectangle ++(744,744);
\filldraw[draw=white,fill=sea,line width=0.3pt] (30945,56499) rectangle ++(696,696);
\filldraw[draw=white,fill=sea,line width=0.3pt] (30945,57195) rectangle ++(684,684);
\filldraw[draw=white,fill=sea,line width=0.3pt] (31629,57195) rectangle ++(12,12);
\filldraw[draw=white,fill=sea,line width=0.3pt] (31629,57207) rectangle ++(672,672);
\filldraw[draw=white,fill=sea,line width=0.3pt] (31641,56499) rectangle ++(48,48);
\filldraw[draw=white,fill=sea,line width=0.3pt] (31641,56547) rectangle ++(660,660);
\filldraw[draw=white,fill=sea,line width=0.3pt] (31689,55755) rectangle ++(792,792);
\filldraw[draw=white,fill=jade,line width=0.3pt] (31860,0) rectangle ++(39294,39294);
\filldraw[draw=white,fill=jade,line width=0.3pt] (31860,39294) rectangle ++(16461,16461);
\filldraw[draw=white,fill=sea,line width=0.3pt] (32301,56547) rectangle ++(180,180);
\filldraw[draw=white,fill=sea,line width=0.3pt] (32301,56727) rectangle ++(1152,1152);
\filldraw[draw=white,fill=sea,line width=0.3pt] (32481,55755) rectangle ++(972,972);
\filldraw[draw=white,fill=jade,line width=0.3pt] (33453,55755) rectangle ++(15399,15399);
\filldraw[draw=white,fill=jade,line width=0.3pt] (48321,39294) rectangle ++(12213,12213);
\filldraw[draw=white,fill=sea,line width=0.3pt] (48321,51507) rectangle ++(4248,4248);
\filldraw[draw=white,fill=jade,line width=0.3pt] (48852,55755) rectangle ++(3717,3717);
\filldraw[draw=white,fill=jade,line width=0.3pt] (48852,59472) rectangle ++(11682,11682);
\filldraw[draw=white,fill=jade,line width=0.3pt] (52569,51507) rectangle ++(7965,7965);
\filldraw[draw=white,fill=sea,line width=0.3pt] (60534,39294) rectangle ++(6400,6400);
\filldraw[draw=white,fill=sea,line width=0.3pt] (60534,45694) rectangle ++(6540,6540);
\filldraw[draw=white,fill=sea,line width=0.3pt] (60534,52234) rectangle ++(6380,6380);
\filldraw[draw=white,fill=sea,line width=0.3pt] (60534,58614) rectangle ++(3420,3420);
\filldraw[draw=white,fill=sea,line width=0.3pt] (60534,62034) rectangle ++(3360,3360);
\filldraw[draw=white,fill=sea,line width=0.3pt] (60534,65394) rectangle ++(5760,5760);
\filldraw[draw=white,fill=sea,line width=0.3pt] (63894,62034) rectangle ++(60,60);
\filldraw[draw=white,fill=sea,line width=0.3pt] (63894,62094) rectangle ++(3300,3300);
\filldraw[draw=white,fill=sea,line width=0.3pt] (63954,58614) rectangle ++(3480,3480);
\filldraw[draw=white,fill=sea,line width=0.3pt] (66294,65394) rectangle ++(900,900);
\filldraw[draw=white,fill=sea,line width=0.3pt] (66294,66294) rectangle ++(4860,4860);
\filldraw[draw=white,fill=sea,line width=0.3pt] (66914,52234) rectangle ++(2140,2140);
\filldraw[draw=white,fill=sea,line width=0.3pt] (66914,54374) rectangle ++(4240,4240);
\filldraw[draw=white,fill=sea,line width=0.3pt] (66934,39294) rectangle ++(4220,4220);
\filldraw[draw=white,fill=sea,line width=0.3pt] (66934,43514) rectangle ++(1600,1600);
\filldraw[draw=white,fill=sea,line width=0.3pt] (66934,45114) rectangle ++(580,580);
\filldraw[draw=white,fill=sea,line width=0.3pt] (67074,45694) rectangle ++(440,440);
\filldraw[draw=white,fill=sea,line width=0.3pt] (67074,46134) rectangle ++(4080,4080);
\filldraw[draw=white,fill=sea,line width=0.3pt] (67074,50214) rectangle ++(2020,2020);
\filldraw[draw=white,fill=sea,line width=0.3pt] (67194,62094) rectangle ++(240,240);
\filldraw[draw=white,fill=sea,line width=0.3pt] (67194,62334) rectangle ++(3960,3960);
\filldraw[draw=white,fill=sea,line width=0.3pt] (67434,58614) rectangle ++(3720,3720);
\filldraw[draw=white,fill=sea,line width=0.3pt] (67514,45114) rectangle ++(1020,1020);
\filldraw[draw=white,fill=sea,line width=0.3pt] (68534,43514) rectangle ++(2620,2620);
\filldraw[draw=white,fill=sea,line width=0.3pt] (69054,52234) rectangle ++(40,40);
\filldraw[draw=white,fill=sea,line width=0.3pt] (69054,52274) rectangle ++(2100,2100);
\filldraw[draw=white,fill=sea,line width=0.3pt] (69094,50214) rectangle ++(2060,2060);
\draw[ink,line width=0.7pt] (0,0) rectangle (71154,71154);
\end{tikzpicture}%
}{The two perfect squared squares, of sides $83{,}028$ and $71{,}154$, made from the skeletons of Figure~8.}

The tiles are listed in \texttt{p5-twelve.txt} and \texttt{m4-eleven.txt}. A separate short program (\texttt{verify.py}) checks from the lists alone that the tiles lie in the board, do not overlap and fill it, that all sides are different, that their gcd is $1$, and the number of nonmultiples. The catalogue has a smaller square with eleven nonmultiples of~$4$, of side~$439$; for $5$ the catalogues give only~$14$. The other upper bounds in Theorem~9.1 are from the catalogues and from rectangles (Theorem~7.4 and Section~\hyperref[open]{10}).

\subsection*{Why the search is finite}

Let $S$ be the set of nonmultiples of $m\ge2$ and $k=|S|$. A \emph{line} is a maximal horizontal or vertical segment made of sides of pieces; where four pieces meet in a point, we let the horizontal line pass and the vertical one end. The horizontal lines are the vertices of a plane graph $G$, and every piece is an edge between the lines that contain its lower and its upper side. The board is one more edge. The vertical lines are the faces of~$G$, or the vertices of its dual.

\wthm{9.3 (SKELETONS)}
Let a perfect squared square, or a perfect squared rectangle with both sides divisible by $m$, have exactly $k\ge1$ nonmultiples of $m$. Then there is a rectangle dissected into $k$ squares of the same sides and some rectangles with both sides divisible by $m$, such that $G$ and its dual are simple, $2$-connected and of minimum degree at least three, and $G$ has, with the board, at most
\[ 2k-2\ \text{ edges if $m$ divides the sides of the board,}\qquad 2k\ \text{ edges if not.} \]
In the second case the board is unchanged; in the first its sides stay divisible by~$m$.\upr

\pf If $k=1$ and $m\nmid n$, the only nonmultiple would touch all four sides of the board, against the order being at least two; if $m\mid n$, one nonmultiple alone violates Theorem~4.2(a). So $k\ge2$. Start with the tiling itself, where the multiples of $m$ count as rectangles. We use two steps. Each keeps the squares of $S$, up to their position, and lowers the number of rectangles.

\emph{Push.} Suppose that a line inside the board touches no square of $S$. Then only rectangles lie along it. Move it to one side until the first of the rectangles there has width~$0$. The distance is a side of a rectangle, so it is divisible by~$m$. All rectangles keep sides divisible by $m$, at least one disappears, and no square of $S$ moves. If $m$ divides the sides of the board, do the same with a side of the board that touches no square of $S$, moving it inwards. If $m\nmid n$, every side of the board touches a square of~$S$, because $n$ is the sum of the tiles along it.

\emph{Merge.} Suppose that two rectangles lie between the same two lines. The part of the board between these lines consists of blocks that reach from one line to the other, and the two rectangles are among them. Permute the blocks until the two are neighbours, and unite them. If a rectangle reaches from one side of the board to the opposite side, then $m$ divides the sides of the board; cut the rectangle off.

After finitely many steps neither is possible. Then every line touches a square of $S$. By Theorem~4.2(a), whose proof holds for rectangles divisible by $m$ in place of tiles, the signed sides at a line add up to $0$ modulo $m$, where the board counts too. So every line touches at least two squares of $S$, or one and the board, if $m\nmid n$. Every square, and the board, has two horizontal and two vertical lines. If $G$ has $V$ vertices, $F$ faces and $E$ edges, then by Euler's formula
\[ 2(E+2)=2(V+F)\le 4k\quad(m\mid n),\qquad 2(E+2)\le4(k+1)\quad(m\nmid n). \]

$G$ has no two parallel edges: two squares of $S$ between the same lines would be equal, two rectangles would have been united, and the distance of the lines is divisible by $m$ for a rectangle but not for a square of $S$. If $m\mid n$, the board is parallel to no square of $S$ for the same reason, and to no rectangle, since that would have been cut off. If $m\nmid n$, it is parallel to no rectangle, and a square of $S$ parallel to it would be the whole board. All this holds for vertical lines too, so the dual is also simple. Since the dual is simple, every vertex of $G$ has degree at least three; since $G$ is simple, the same holds for the dual. Finally, suppose that a part of $G$ hangs at a single vertex. Take the one without the board edge. At all its other vertices the widths of the pieces above and below balance, so its highest and its lowest line are both the common vertex, and all its pieces have height~$0$. This is impossible, so $G$ is $2$-connected. \pmark

As a test, a separate program (\texttt{reduce.py}) carried out the two steps on $14{,}715$ perfect rectangles. All $302$ skeletons that came out are in the lists of the search below.

\subsection*{The searches}

\lead{Graphs.} By Theorem~9.3 a bound for one $m$ needs only finitely many graphs. The program \texttt{plantri}~\cite{18} lists them all; duality lets us assume $V\le F$. For each graph \texttt{skel.cc} and \texttt{check.py} go through all residues modulo $m$ of the heights that satisfy the law at every line and have exactly $k$ edges that are not $0$. They reject the graph if two squares are forced to be equal, if a rectangle is forced to have a side~$0$, or if the residues do not lift to integers on both axes. If $m\nmid n$, they also use that the board is a square: seen as an electrical network, $G$ without the board must conduct less than $1$ when the rectangles are deleted and more than $1$ when they are contracted. Without rectangles the $k$ squares would fill the board, against the order being at least $21$~\cite{4}; otherwise a rectangle carries current, and both inequalities are strict. The result:

\begin{center}\small\begin{tabular}{@{}llccl@{}}\toprule
$m$ & case & $k$ up to & edges & left after lifting\\\midrule
$4$ & $4\mid n$ & $11$ & $20$ & $13$ graphs up to $18$ edges, all with $k=10$\\
$5$ & $5\mid n$ & $13$ & $24$ & none\\
$5$ & $5\nmid n$ & $11$ & $22$ & only $k=9,10$; the network test rejects them\\
$7$ & $7\mid n$ & $13$ & $24$ & none\\
$7$ & $7\nmid n$ & $12$ & $24$ & only $k=9,10$; the network test rejects them\\\bottomrule
\end{tabular}\end{center}

This proves the lower bounds for $5$ and~$7$. The searches took about an hour on one processor core of a busy machine, most of it for $23$ and $24$ edges. In these programs two squares count as forced to be equal if they agree at two random solutions modulo the prime $2^{31}-1$. This alone would not be a proof, since it could, with a very small probability, reject a graph wrongly.

A second program (\texttt{graphtest.cc}), which shares only the lists of \texttt{plantri} with the first, repeated the searches for $5$ and~$7$ and found the same number of candidates at every step. It decides exactly whether two squares are forced to be equal: the ranks needed can be computed modulo $2^{31}-1$, because by Hadamard's inequality all minors are smaller. The numbers of graphs in the lists agree with a count that does not use \texttt{plantri} (\texttt{rooted.py}).

\lead{Ten nonmultiples of four.} If $4\nmid n$, ten is impossible by hand. Let $t$ of the ten sides be $\equiv2\pmod4$. The area modulo $8$ gives $n^2\equiv(10-t)+4t=10+3t$. If $n$ is odd, then $t=5$ and only five sides are odd; if $n\equiv2\pmod4$, then $t=6$ and only four are. Both contradict Theorem~1.2(a). If $4\mid n$, then $t=2$, because $t=10$ would leave no odd side, and by Theorem~9.3 we need at most $18$ edges. The $13$ graphs that remain have $14$, $15$ or $18$ edges. For each, for each choice of the rectangle edge that is the board and for all choices of the directions of the other rectangles, there are $8448$ cases in all. In each of them the equations that make the ten pieces squares contradict the inequalities that make all widths and heights positive. \texttt{exact\_ten.py} finds for each case a nonnegative combination of the inequalities that vanishes, in rational arithmetic, and \texttt{verify\_ten.py}, which shares no code with it, checks all $8448$ combinations ($23$ and $5$ seconds). A third program (\texttt{ten4.py}) agrees.

\emph{What rests on one program for $m=4$.} The search over graphs was run by one program, with the random test for equal sides. The exact certificates for ten cover only the $13$ graphs that this search leaves. So the exclusion of ten for $4\mid n$ depends on this one search. That eleven is impossible if $4\mid n$ is confirmed by a second program, see below.

\lead{All primes at once.} \texttt{allprimes.cc} uses one axis only, as in Section~5. It lists the multigraphs whose vertices are the residue classes of the heights and whose edges are the $k$ nonmultiples. By Theorem~4.2(b) the sides balance at every class. It is enough to take connected multigraphs in which every class has at least three ends. The board counts as an end at the classes of $0$ and~$n$ if $p\nmid n$. A class with only two ends would force two equal sides, or a tile as large as the board. A component without the board balances by itself, so by the first row of the table below it has at least ten edges, and at least thirteen for $p\ge7$. If $p\mid n$, two such components have more than $14$ edges. If $p\nmid n$ and $p\ge7$, at most one edge is left for the component of the board, too few for three ends at both classes. For $p=5$ and $p\nmid n$ this argument is needed only for $k=10$, where no edge is left, since the table lists $5$ for every larger~$k$. Residues exist only if $p$ divides a determinant $D$ that depends only on the graph. If $p\nmid n$ and $D\le0$, the areas of the $k$ squares add up to at least $n^2$ by the Cauchy--Schwarz inequality. Then they fill the board, but a perfect squared square has at least $21$ tiles~\cite{4}. So $D>0$, and each graph leaves finitely many primes. For these the program lifts the residues, demands different sides (with the same random test as above), and splits the classes into heights. The primes for which something remains are:

\begin{center}\small\begin{tabular}{@{}lcccccc@{}}\toprule
$k$ & $\le9$ & $10$ & $11$ & $12$ & $13$ & $14$\\\midrule
$p\mid n$ & none & $5$ & none & $5$ & $5,7$ & $5,7,11,13$\\
$p\nmid n$ & none & none & $5$ & $5,7$ & $5,7,11$ & $5,7,11,13$\\\bottomrule
\end{tabular}\end{center}

This gives the lower bounds for $p\ge11$. The search over graphs with at most $24$ edges, done for all primes at once (\texttt{allgraph.cc}), confirms without this program that at least $14$ sides are not divisible by $p$ if $p\mid n$, for every $p\ge5$, and at least $13$ if $p\nmid n$, for every $p\ge7$. The bound $14$ for $13\nmid n$ and the bound $15$ for $p\ge17$ rest on \texttt{allprimes.cc} alone. What remains for $5$ and $7$ below the values of Theorem~9.1 is excluded by the search over graphs. The two runs for $k=14$ take about five minutes, all others together less than two.

\lead{A second program for twelve.} Version~7 had the bound twelve for every prime $p\ge5$ from one program, run once. It is now confirmed without any of its code: for $p\ge7$ by the table, and for $p=5$ by \texttt{twoaxis.cc}, which for one fixed $m$ uses the corner law of Lemma~4.4 at every height on both axes (seconds for each case). The same program confirms that eleven is impossible for $m=4$ if $4\mid n$, and twelve for $m=5$ if $5\mid n$.

\subsection*{Nine deletions}

\textit{Proof of Theorem 9.2(a).}\ We may assume that the gcd is $1$. Let nine deletions leave the gcd $f$. By Theorem~1.3(b), $4\nmid f$, and no prime $p\ge5$ divides $f$, because there are at least ten nonmultiples of~$p$. If $3\nmid f$, then $f\le2$. If $3\mid f$, there are at most nine nonmultiples of $3$, so by Theorem~1.2 there are exactly nine and $3\mid n$. The deleted tiles are these nine, and all other sides are divisible by $f$. It remains to exclude that the other sides are all divisible by $M=6$, or all by $M=9$.

The search of Section~5 for $p=3$, $3\mid n$ and nine edges gives $524$ level graphs. \texttt{refine.py} gives the heights in these graphs all possible residues modulo $M$ and imposes Theorem~4.2 modulo $M$, a lift to integers and different sides. For $M\mid n$ nothing remains; otherwise $8$ labelled graphs remain for $M=6$ and $24$ for $M=9$. In each of them the class of $n$ has distance three from the class of~$0$, in the graph whose vertices are the residue classes modulo $M$ and whose edges are the nine tiles. Let $\varphi$ be the distance of a height's class from the class of~$0$. It changes by at most one along a nonmultiple of $M$ and not at all along a multiple, so Theorem~4.1 gives
\[ 3n=\sum_i s_i\bigl(\varphi(y_i+s_i)-\varphi(y_i)\bigr)\le\sum_{i=1}^{9}s_i . \]
By the Cauchy--Schwarz inequality $\sum s_i^2\ge(3n)^2/9=n^2$, with equality only if the nine sides are equal. They are not, so their area is larger than the board. This is a contradiction. The factors $1$, $2$ and $3$ occur: delete nine even tiles of the square of side $110$ in Theorem~1.4, or its eight odd tiles and one more, or the nine nonmultiples of $3$ in the square of side $1026$. \pmark

The program takes less than half a minute. \texttt{twoaxis.cc} finds the same without the $524$ graphs: no square has exactly nine nonmultiples of $6$ or of $9$ if $3\mid n$.

\stitle{10}{What is open}\label{open}

\lead{Primes from seven on.} Theorem~9.1 leaves open the exact minimum for $7$ if $7\mid n$, where it is $14$ or $15$, and for every prime from $11$ on. For $p>252$ Theorem~8.1, which is in Lean, gives at least eleven if $p$ divides the board or a tile; otherwise all tiles count, and there are at least $21$ \cite{4}.
In the $47{,}404$ squares of the catalogues \cite{1} of simple squares of orders $21$ to $29$ and compound squares of orders $24$ to $33$ (\texttt{probes/catalogue.py}) the
smallest numbers of nonmultiples are, for squares with $p\mid n$ and with $p\nmid n$
respectively, $14$ and $14$ for $p=5$, $15$ and $13$ for $p=7$, and $16$ and $17$ for $p=11$.
Lean checks one square for each of these six numbers (\texttt{TileGcd/Catalogue.lean}), so they are upper bounds for the minima. That no square in the catalogues has fewer is not checked in Lean. By Theorem~7.4 rectangles give upper bounds too: for $p=13$ and $p\mid n$ at most $15$, from a $1547\times1677$ rectangle of order~$20$, and for $p=17$ and $p\mid n$ at most $17$, from a $323\times357$ rectangle of order~$18$ (both computed).

\lead{A proof without a search.} Is there a proof without a computer that a primitive perfect squared square cannot have exactly ten sides not divisible by~$4$? Section~9 has one if $4\nmid n$.

\lead{Rectangles.} The exact minimum over all primitive rectangles is proved here for $p=2$ and $p=3$.
A computation that is not verified in Lean (\texttt{probes/rect.py}, \texttt{notes/rect.md}) indicates that the
values in the table of Section~7 are also the minima for $p=5,7,11$. In Theorem~7.3(a) ten is not attained for $m=4$, by Theorem~9.1. In Theorem~7.3(b) six is not attained: a computation on one axis, not verified in Lean, excludes six and seven if $p\nmid W$, and for $p\mid W$ there are at least ten by Theorem~6.2. A formal proof would need a version of the search in Section~6 for rectangles: with the shorter side of the board on the search axis, the width as a separate unknown, and a tile as wide as the shorter side treated apart from the board edge. Whether eight is attained is open.

\stitle{11}{Lean verification and old numbers}\label{lean}

The formalization, \href{https://github.com/Sinity/tilings}{github.com/Sinity/tilings}, uses Lean~4.37.1 and Mathlib~4.37.1 \cite{9}. The files
\texttt{Challenge/TileGcd.lean} and \texttt{Challenge/TilePrimes.lean} contain the definitions and the statements, without proofs, and are short enough to read. The second has Theorems 1.2(d), 1.3(b), 4.5, 7.4 and~8.1, Lemmas 4.4 and~8.2 and the example with twelve nonmultiples of~$4$; Theorem~7.4 also uses the filling lemma from the Lean proof of~\cite{17}. The definitions are \lean{Rect} and \lean{nonmult}, and for Section~8, where equal
sides are allowed, \lean{Repeated.SquareTiling} and \lean{Repeated.nonmult}. The statements about examples give the board, the
order and, where this paper lists them, the sides that are not multiples of $m$; the
coordinates are in the proof files. The examples are checked by kernel evaluation of containment, separation and area.

Lemmas 5.1 and~6.1 and Theorem~5.2 are about the structure
\lean{Net} in \texttt{TileGcd/Graph.lean} and are not restated in the challenge files. The
hand argument for three and four edges in Section~6 is an illustration and not a separate Lean lemma. The six squares for $p=5,7,11$ in Section~\hyperref[open]{10} are in \texttt{TileGcd/Catalogue.lean} and, like \lean{Packed.rational}, not restated in the challenge files.
Theorems 9.1 to~9.3 and the other computations in Section~\hyperref[open]{10} are not in Lean. The programs are in \texttt{computations/tile-gcd/}, those for Section~\hyperref[minima]{9} in its folder \texttt{probes/nonmultiples/}.

For every theorem with a Lean name in this paper Lean reports only the axioms
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. There is no \texttt{native\_decide}. The README of the repository says how to build the project.

The last column of the table gives the numbers in version~5 (Hexagon 2612.05700) of \emph{The tile gcd of perfect squared rectangles under deletion}, which this paper continues, and, marked O, the places in version~2 of
\emph{Odd tiles in a perfect squared square} \cite{6}, which it contains; O alone is the theorem on its first page.

\begin{center}\footnotesize\renewcommand{\arraystretch}{.96}
\begin{tabular}{@{}p{19mm}>{\raggedright\arraybackslash}p{103mm}p{22mm}@{}}
\toprule
{\sffamily\bfseries Here}&{\sffamily\bfseries Lean name (namespace \texttt{TileGcd})}&{\sffamily\bfseries Before}\\\midrule
1.1 & \lean{delete_seven} & 1.1\\
1.2 & \lean{eight_nine}, \lean{nine_ten}, \lean{ten_nonmult}, \lean{ten_nonmult_four_square}; also \lean{eight_nonmult_modulus} & 1.3, 1.5, O\\
1.3 & \lean{delete_eight_double}, \lean{delete_nine_not_four}; for odd primes alone \lean{delete_eight} & 1.4, weaker\\
1.4 & \lean{Witness.eight_deletions_change}, \lean{Witness.nine_odd}, \lean{Witness.nine_odd_order}, \lean{Witness.nine_deletions_change}, \lean{Witness.ten_deletions_change} & 1.2, 1.5, O\\
2.1 & \lean{scale}, \lean{transfer} & 2.1\\
2.2 & \lean{exists_rect}, \lean{Packed.rational} & 2.2, O 4\\
3.1, 3.2 & \lean{eight_nonmult_of_dvd}, \lean{eight_nine} & O 2, O 3\\
Figs.~1, 3 & \lean{Witness.four_witnesses} (Figure 3) & O, Figs.~1, 2\\
4.1, 4.2 & \lean{potential}, \lean{level_law}, \lean{class_law} & 3.1, 3.2\\
4.3 to 4.5 & \lean{ten_nonmult_four}, \lean{corner_law}, \lean{ten_nonmult_four_square} & new\\
Figure 4 & \lean{Witness.level_sums}, \lean{Witness.surrounded} & Figure 3\\
5.1, 5.2 & \lean{net_zero}, \lean{net_one}, \lean{nine_le_of_net}, \lean{ten_le_of_net} & 4.1, 4.2\\
5.3 & \lean{nine_nonmult_of_dvd}, \lean{nine_nonmult_of_not_dvd}, \lean{Witness.nine_rect} & 4.3\\
\end{tabular}\par\nobreak\vspace{-1pt}\end{center}

\vspace{-9pt}\begin{center}\footnotesize\renewcommand{\arraystretch}{.96}
\begin{tabular}{@{}p{19mm}>{\raggedright\arraybackslash}p{103mm}p{22mm}@{}}
6.1 & \lean{Net.two_le}, \lean{Net.three_le} & 5.1\\
6.2 & \lean{ten_nonmult_rect}, \lean{ten_nonmult} & new\\
7.1 & \lean{three_nonmult}, \lean{delete_two} & 6.1\\
7.2 & \lean{Witness.sharp_two}, \lean{Witness.three_deletions_change} & 6.2\\
7.3 & \lean{eight_nonmult_of_dvd}, \lean{ten_nonmult_four}, \lean{six_nonmult_rect}, \lean{card_mod_three}, \lean{five_nonmult_of_three} & 6.3; 6 in (a)\\
Table, \S7 & \lean{Witness.witness_three}, and the same for \lean{five}, \lean{seven}, \lean{eleven} & Table, \S6\\
7.4 & \lean{least_nonmult}, \lean{squareCounts_eq}, \lean{exists_square}; example \lean{Witness.twelve_four_rect}, \lean{Witness.twelve_four_square} & new\\
8.1 & \lean{Repeated.modulus_bound_rect}, \lean{Repeated.prime_le_rect}, \lean{Repeated.delete_factor_le_rect} & 7.1, 7.2, weaker\\
8.2 & \lean{Packed.rigid} & new\\
Before 8.1 & \lean{Repeated.modulus_bound}, \lean{Repeated.prime_le}, \lean{Repeated.prime_lt_two_pow}, \lean{Repeated.delete_factor_le} & 7.1\\
 & \lean{Repeated.prime_lt_sq}, \lean{Repeated.prime_lt_four_pow} & 7.2\\
9.1 to 9.3 & not in Lean & new\\
\S10 & \lean{Catalogue.five_dvd} and five more & \S8\\
Figs.~5, 6, 7 & & Figs.~4, 1, 5\\
\bottomrule
\end{tabular}\end{center}

\references
\bibentry{1}{S.~E.~Anderson, \href{https://www.squaring.net/sq/ss/s-pss.html}{\emph{`Special' perfect squared squares}}, section ``Element parity counts in PSSs'', and the catalogues of \href{https://www.squaring.net/sq/ss/spss/spss.html}{simple} and \href{https://www.squaring.net/sq/ss/cpss/cpss.html}{compound} perfect squared squares, squaring.net, read 22~December 2026.}
\bibentry{2}{R.~L.~Brooks, C.~A.~B.~Smith, A.~H.~Stone and W.~T.~Tutte, \href{https://doi.org/10.1215/S0012-7094-40-00718-9}{\emph{The dissection of rectangles into squares}}, Duke Math.\ J. \textbf{7} (1940), 312--340.}
\bibentry{3}{C.~J.~Bouwkamp, \href{https://dwc.knaw.nl/DL/publications/PU00018294.pdf}{\emph{On the dissection of rectangles into squares, II}}, Proc.\ Kon.\ Ned.\ Akad.\ Wetensch. \textbf{50} (1947), 58--71.}
\bibentry{4}{A.~J.~W.~Duijvestijn, \href{https://doi.org/10.1016/0095-8956(78)90041-2}{\emph{Simple perfect squared square of lowest order}}, J.\ Combin.\ Theory Ser.~B \textbf{25} (1978), 240--243.}
\bibentry{5}{Sinity, \href{https://hexagonmath.org/2612.05700v2}{\emph{The tile gcd of perfect squared rectangles under deletion}}, version~3, Hexagon 2612.05700v2, 2026.}
\bibentry{6}{Sinity, \href{https://hexagonmath.org/2612.05367}{\emph{Odd tiles in a perfect squared square}}, Hexagon 2612.05367, version~2, 2026.}
\bibentry{7}{M.~Dehn, \href{https://doi.org/10.1007/BF01444289}{\emph{\"Uber Zerlegung von Rechtecken in Rechtecke}}, Math.\ Ann. \textbf{57} (1903), 314--332.}
\bibentry{8}{B.~Sadeghi Bigham, M.~Davoodi Monfared, S.~Mazaheri and J.~Kheyrabadi, \href{https://doi.org/10.3390/math12071027}{\emph{Tiling rectangles and the plane using squares of integral sides}}, Mathematics \textbf{12}(7) (2024), 1027.}
\bibentry{9}{The Lean community, \href{https://github.com/leanprover-community/mathlib4}{\emph{Mathlib}}; L.~de Moura and S.~Ullrich, \href{https://doi.org/10.1007/978-3-030-79876-5_37}{\emph{The Lean~4 theorem prover and programming language}}, CADE~28, LNCS, Springer, 2021, 625--635.}
\bibentry{10}{I.~Feshchenko, D.~Radchenko, L.~Radzivilovsky and M.~Tantsiura, \href{https://arxiv.org/abs/0809.1883}{\emph{Dissecting brick into bars}}, arXiv:0809.1883, 2008. Kanel-Belov's proof is in Section~3.}
\bibentry{11}{R.~Kenyon, \href{https://arxiv.org/abs/math/9411215}{\emph{Tiling a rectangle with the fewest squares}}, J.\ Combin.\ Theory Ser.~A \textbf{76} (1996), 272--291; arXiv:math/9411215.}
\bibentry{12}{T.~Keleti, S.~Lacina, C.~Liu, M.~Liu and J.~R.~Tuir\'an~Rangel, \href{https://arxiv.org/abs/2201.11545}{\emph{Tiling of rectangles with squares and related problems via Diophantine approximation}}, arXiv:2201.11545, 2022.}
\bibentry{13}{C.~Freiling and D.~Rinne, \href{https://intlpress.com/site/pub/files/_fulltext/journals/mrl/1994/0001/0005/MRL-1994-0001-0005-a003.pdf}{\emph{Tiling a square with similar rectangles}}, Math.\ Res.\ Lett. \textbf{1} (1994), 547--558.}
\bibentry{14}{J.~H.~Conway, \emph{Mrs Perkins's quilt}, Proc.\ Cambridge Philos.\ Soc. \textbf{60} (1964), 363--368. Not seen by us; cited after \cite{12}.}
\bibentry{15}{D.~Fomin, \href{https://arxiv.org/abs/2103.10523}{\emph{Elementary proof for the bounds of the complexity of a planar multigraph and the size of a prime rectangular squaring}}, arXiv:2103.10523, 2021.}
\bibentry{16}{P.~Perrier, \href{https://arxiv.org/abs/2605.01944}{\emph{An algebraic approach to the arithmetic of square tilings}}, arXiv:2605.01944v2, 2026.}
\bibentry{17}{Sinity, \href{https://hexagonmath.org/2612.06070}{\emph{One square of each size, and other tilings by different squares}}, version~8, Hexagon 2612.06070, 2026. Lemma~1 is proved in Lean.}
\bibentry{18}{G.~Brinkmann and B.~D.~McKay, \href{https://users.cecs.anu.edu.au/~bdm/plantri/}{\emph{Fast generation of planar graphs}}, MATCH Commun.\ Math.\ Comput.\ Chem. \textbf{58} (2007), 323--357; program \texttt{plantri}, version~5.5.}
\provenance{Sinity directed the project. The mathematics, the Lean formalization, the computations and
this text were produced by AI systems: OpenAI Codex (GPT-6.3 Astra) and Anthropic Claude
(Fable~5.2, Opus~5.5 and Opus~5.6). The correctness of the theorems marked with a Lean name rests on
the Lean verification, whose scope Section~11 states; the computations marked as such are not part of it; no human mathematical review has taken place. Code is released under
Apache-2.0 and this paper under CC~BY~4.0.}
\vspace{6pt}
{\small\sffamily\color{muted}\textbf{MSC 2020:} 52C20 (primary); 05B45, 11A05, 68V15.\quad
\textbf{Keywords:} perfect squared square, perfect squared rectangle, odd tiles, greatest common divisor, Lean, Mathlib.\par}
\end{document}